\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3A3F47}
\definecolor{phaseblue}{HTML}{1F5AA6}
\definecolor{phasebluefill}{HTML}{DCEAF7}
\definecolor{counterred}{HTML}{B82E24}
\definecolor{counterredfill}{HTML}{F8E4E2}
\definecolor{accentamber}{HTML}{B8560C}
\definecolor{accentamberfill}{HTML}{FDECE0}

\newcommand{\papertitle}{Macroscopic Cycle Winding and Exponential Counterflow Cancellation\\[0.14em]
  in the Three-Dimensional Bose--Hubbard Mott Insulator}
\newcommand{\pdfpapertitle}{Macroscopic Cycle Winding and Exponential Counterflow Cancellation in the Three-Dimensional Bose-Hubbard Mott Insulator}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 25, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Macroscopic permutation-cycle winding, volume-independent neutral counterflow, prescribed-label signed bounds, and exponential winding cancellation in the three-dimensional Bose-Hubbard Mott insulator},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{mottthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{mottrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{mottthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{mottrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.48\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.38\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\seam}{\operatorname{seam}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cO}{\mathcal O}
\newcommand{\cF}{\mathcal F}
\newcommand{\Hphys}{H_{\mathrm{phys}}}
\newcommand{\Hlab}{H_{\mathrm{lab}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.0pt}{17.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In Feynman's path-integral representation of a lattice Bose gas, the equilibrium superfluid stiffness \(\Upsilon_{i,L}\) along axis \(i\) is governed by the variance of the total torus winding number \(W_i = \sum_{\cC} W_{\cC,i}\) summed over permutation cycles \(\cC\). In the ideal Bose gas at fixed inverse temperature \(\beta\), distinct cycles have uncorrelated signed windings, so vanishing stiffness precludes \(\sqrt{L}\)-scale winding of individual cycles. When macroscopic cycles emerge inside a three-dimensional Mott insulator without condensation or superfluidity, do they remain locally tangled, or do individual macroscopic cycles wind globally at the superfluid scale \(\sqrt{L}\) while inter-cycle counterflow cancels the net winding? We prove unconditionally that the second picture holds in the exact continuous-time canonical Gibbs state of the standard single-component, single-orbital three-dimensional Bose--Hubbard model at unit filling \(N = L^3\) on periodic cubic tori \(\Lambda_L = (\Z/L\Z)^3\), with no occupation cutoff or external bath. At strong coupling (\(t/U \ll 1\)) and temperatures well below the virtual two-hop superexchange scale \(2t^2/U\) (large \(s = 2\beta t^2/U\)), uniformly down to arbitrarily small \(t/U > 0\) and for all sufficiently large \(L\), the system is a genuine Mott insulator: one-body correlations decay exponentially, the condensate fraction vanishes, and the superfluid stiffness is exponentially small (\(\beta L\,\Upsilon_{i,L} = \E[W_i^2] \le C\ee^{-L}\)). Yet with volume-independent positive probability, the total winding vanishes identically along all three spatial axes (\(W_1 = W_2 = W_3 = 0\)) while a single macroscopic cycle containing a positive fraction of all particles winds at the diffusive scale \(\abs{W_{\cC,i}} \ge b(s)\sqrt{L}\), forcing exact opposite-sign compensation by partner cycles (with exact orientation symmetry for any fixed finite set of particle labels). Splitting \(\E[W_i^2] = I_L + J_L\) into intra-cycle (\(I_L = \E[\sum_{\cC} W_{\cC,i}^2]\)) and inter-cycle (\(J_L = \E[\sum_{\cC\ne\cD} W_{\cC,i} W_{\cD,i}]\)) second moments, both \(I_L\) and its macroscopic-cycle part grow at least linearly in \(L\), whereas inter-cycle correlations cancel them to exponential precision (\(0 < 1 + J_L/I_L = O(\ee^{-L}/L)\), with expected per-cycle cancellation residual at most \(\ee^{-L/2}\)). Physically, virtual two-hop superexchange swaps particle labels without net charge transport, realizing single-species neutral counterflow inside a Mott insulator. The proof combines a random-switch Dirichlet-energy and discrete Stokes duality bound, a fourth-moment dyadic response estimate ruling out rare-event concentration, and an imaginary-time tilt bound; all twenty-five public theorems are verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

In Feynman's path-integral formulation of bosonic quantum statistical mechanics~\cite{Feynman1953}, thermal expectation values on a periodic cubic torus \(\Lambda_L = (\Z/L\Z)^3\) (\(V = L^3\)) are governed by closed imaginary-time worldlines that return after a permutation \(\sigma \in S_N\) of the \(N\) identical bosons. Two global topological properties of these worldlines play central roles. The first is the emergence of macroscopic permutation cycles, which S\"ut\H{o} proved is equivalent to Bose--Einstein condensation (BEC) in the ideal Bose gas~\cite{Suto1993,Suto2002}. The second is spatial winding across the periodic boundaries: by the Pollock--Ceperley formula~\cite{Pollock1987,Ceperley1995}, the equilibrium superfluid stiffness (helicity modulus) along coordinate axis \(i \in \{1,2,3\}\) is proportional to the variance of the total integer winding number \(W_i\),
\begin{equation}\label{eq:intro-pc}
  \beta L\,\Upsilon_{i,L} = \beta F_{i,L}''(0) = \E\bigl[W_i^2\bigr],
  \qquad
  \Upsilon_{i,L} = \frac{L^2}{V} F_{i,L}''(0),
\end{equation}
where \(F_{i,L}(\varphi) = -\beta^{-1}\log \Tr\,\ee^{-\beta \Hphys^{(i)}(\varphi)}\) is the total free energy under a uniform Peierls twist of total angle \(\varphi\) along axis \(i\)~\cite{Fisher1973,Rousseau2014}. In the ideal Bose gas~\cite{Pollock1987,Holzmann1999}, conditioned on the permutation cycle decomposition, the signed windings of distinct cycles are symmetric and uncorrelated, so the mixed winding second moment vanishes and \(\beta L\,\Upsilon_{i,L} = \E[W_i^2] = \E[\sum_{\cC} W_{\cC,i}^2]\). At fixed \(\beta\), vanishing limiting superfluid stiffness therefore forces \(\E[\sum_{\cC} W_{\cC,i}^2] = o(L)\), ruling out \(\Omega(\sqrt{L})\) individual-cycle winding with nonvanishing probability.

Once strong local repulsion suppresses charge fluctuations, this second-moment lock between individual cycles and total winding breaks down. Consider the standard single-component, single-orbital Bose--Hubbard model~\cite{Fisher1989,Jaksch1998} on \(\Lambda_L\) at canonical unit filling \(N = V = L^3\), with no local occupation cutoff and no external bath:
\begin{equation}\label{eq:intro-Hphys}
  \Hphys = -t \sum_{x\in\Lambda_L}\sum_{i=1}^{3} \bigl(b_{x+e_i}^\dagger b_x + b_x^\dagger b_{x+e_i}\bigr)
    + \frac{U}{2} \sum_{x\in\Lambda_L} n_x(n_x - 1),
  \qquad U > 0,
\end{equation}
where \(e_i\) denotes the unit forward shift along axis \(i\) modulo \(L\) and \(n_x = b_x^\dagger b_x\); for \(L \ge 3\), the hopping sum coincides with \(-t\sum_{\langle x,y\rangle}(b_x^\dagger b_y + b_y^\dagger b_x)\) over undirected nearest-neighbor bonds counted once (while retaining oriented bond multiplicities at \(L = 1, 2\); see Section~\ref{subsec:duhamel}). In the strong-coupling regime \(r := t/U \ll 1\) at temperatures below the virtual two-hop superexchange scale \(2 t^2/U\) (so that the dimensionless superexchange time \(s := 2\beta t^2/U\) is large while \(\beta U = s/(2r^2)\)), the companion paper~\cite{MisakiMottCycles} proved that macroscopic real-particle permutation cycles (\(\liminf_{L\to\infty} P_{2,L} > 0\)) coexist in the exact canonical Gibbs state with exponential decay in \(\dist(x,y)\) of one-body correlations \(G_L(x,y) = \langle b_x^\dagger b_y\rangle\), vanishing Penrose--Onsager condensate fraction~\cite{Penrose1956} (\(\norm{G_L}/L^3 \to 0\)), and exponentially small equilibrium superfluid stiffness (\(\Upsilon_{i,L} \le C\ee^{-cL}\)).

That coexistence theorem left open a sharp structural question about the topology of the macroscopic cycles themselves. Expanding \(W_i^2 = (\sum_{\cC} W_{\cC,i})^2\) splits the Pollock--Ceperley variance~\eqref{eq:intro-pc} into intra-cycle (self) and inter-cycle (cross) second moments:
\begin{equation}\label{eq:intro-split}
  I_L := \E\biggl[\sum_{\cC} W_{\cC,i}^2\biggr],
  \qquad
  J_L := \E\biggl[\sum_{\cC} \sum_{\cD \ne \cC} W_{\cC,i} W_{\cD,i}\biggr],
  \qquad
  I_L + J_L = \E\bigl[W_i^2\bigr] = \beta L\,\Upsilon_{i,L}.
\end{equation}
A priori, exponential decay of \(I_L + J_L\) admits two diametrically opposite microscopic pictures inside the Mott insulator. One possibility, suggested by local ring-exchange heuristics in solid \(^{4}\mathrm{He}\)~\cite{Ceperley2004}, is that macroscopic cycles wander only locally or fold back on themselves without wrapping globally around the torus, leaving the macroscopic self-winding moment \(X_L\) tiny or sublinear (and \(I_L\) itself sublinear if short cycles likewise fail to wind globally). The opposite possibility is a microscopic single-species analogue of neutral counterflow~\cite{Kuklov2003,Sellin2018}: individual macroscopic cycles wind across the torus at the full three-dimensional superfluid scale \(\abs{W_{\cC,i}} = \Omega(\sqrt{L})\) with volume-independent positive probability, producing linear self-winding moments \(X_L, I_L = \Omega(L)\), while inter-cycle correlations drive \(J_L\) negative and cancel \(I_L\) to exponential precision in \(L\).

The present paper proves unconditionally that the second picture holds in the exact continuous-time canonical Gibbs state of~\eqref{eq:intro-Hphys}. In fact, we establish five progressively stronger manifestations of this counterflow mechanism under a single set of shared thresholds:
\begin{enumerate}
  \item \emph{Exact continuous-time path measure and full support.} We construct the canonical Gibbs measure directly on continuous-time real-timestamp histories (\(\beta > u_1 > \dots > u_n > 0\)), identify it with the Duhamel pure-hop and uniformized discrete-history ensembles, prove the exact cycle-character trace identity and twist curvature formula~\eqref{eq:intro-pc}--\eqref{eq:intro-split}, and verify that every assignment of integer winding 3-vectors across cycles carries positive weight whenever \(t > 0\).
  \item \emph{Uniform linear self-winding and exponential total suppression.} For every \(s \ge s_0\) and all \(0 < r \le R(s)\) uniformly in \(r\) and along all integers \(L \ge L_0(s)\), \(I_L/L \ge a > 0\) whereas \(0 < I_L + J_L = \beta L\,\Upsilon_{i,L} \le C\ee^{-L}\), forcing \(J_L/L \le -a/2\) and \(0 < 1 + J_L/I_L \le C\ee^{-L}/(aL)\).
  \item \emph{Macroscopic-cycle restriction and volume-independent same-cycle probability.} Restricting the squared winding sum strictly to macroscopic cycles of length at least \(\delta L^3\) gives \(S_{\delta,i} := \sum_{\abs{\cC}\ge \delta L^3} W_{\cC,i}^2\) and \(D^{\mathrm{off}}_{\delta,i} := \sum_{\abs{\cC}\ge \delta L^3}\sum_{\cD\ne\cC} W_{\cC,i} W_{\cD,i}\). We prove that the neutral event \(E_i\) on which the total winding vanishes identically along all three spatial axes while a \emph{single} cycle satisfies both \(\abs{\cC} \ge \delta L^3\) and \(\abs{W_{\cC,i}} \ge b\sqrt{L}\) has \emph{volume-independent} positive probability \(\mu(E_i) \ge p > 0\).
  \item \emph{Per-cycle absolute residual and exact neutral cancellation.} On \(E_i\), exact neutrality enforces the pointwise compensation \(\sum_{\cD\ne\cC} W_{\cD,i} = -W_{\cC,i}\) and the exact integral identity \(\int_{E_i} D^{\mathrm{off}}_{\delta,i}\,d\mu = -\int_{E_i} S_{\delta,i}\,d\mu\). Unconditionally, the per-cycle absolute cancellation residual obeys \(\E[\sum_{\cC}\abs{W_{\cC,i}^2 + \sum_{\cD\ne\cC} W_{\cC,i} W_{\cD,i}}] \le \ee^{-L/2}\), yielding \(\abs{1 + Y_L/X_L} \le \ee^{-L/2}/(aL)\) for \(X_L = \E[S_{\delta,i}]\) and \(Y_L = \E[D^{\mathrm{off}}_{\delta,i}]\).
  \item \emph{Prescribed particle labels, sign symmetry, and conditional winding.} For any preselected subset \(P\) of distinct particle labels with \(\abs{P} \le \delta L^3/2\), both prescribed orientations \(u \in \{+1,-1\}\) of a neutral macroscopic cycle containing \(P\) have identical probability \(\mu(F_+(P)) = \mu(F_-(P)) \ge (p/2)(\delta/2)^{\abs{P}}\) and are disjoint whenever \(P \ne \varnothing\); for every fixed cardinality \(k = \abs{P} \ge 1\), conditioning purely on \(P\) lying in a common macroscopic cycle preserves this volume-independent positive lower bound for both orientations.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (7.65,5.25);

  \fill[phasebluefill]
    (1.15,2.45) -- (4.72,2.45)
    .. controls (4.66,2.78) and (4.60,3.08) .. (4.52,3.38)
    .. controls (4.42,3.88) and (4.28,4.58) .. (4.16,5.25)
    -- (1.15,5.25) -- cycle;

  \draw[phaseblue,line width=0.95pt] (1.15,2.45) -- (4.72,2.45);
  \draw[phaseblue,densely dashed,line width=0.95pt]
    (4.72,2.45) .. controls (4.66,2.78) and (4.60,3.08) .. (4.52,3.38)
    .. controls (4.42,3.88) and (4.28,4.58) .. (4.16,5.25);

  \draw[subgray!70,dotted,line width=0.85pt]
    (7.10,0.95) .. controls (6.82,2.10) and (6.52,3.60) .. (6.35,5.25);

  \draw[counterred,line width=1.1pt] (1.23,3.38) -- (4.52,3.38);
  \fill[counterred] (2.30,3.38) circle (1.75pt);
  \fill[counterred] (3.41,3.38) circle (1.75pt);
  \fill[counterred] (4.52,3.38) circle (1.85pt);
  \draw[subgray!55,densely dotted,line width=0.55pt] (4.52,0.95) -- (4.52,3.38);

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.30,5.12) {(a)};

  \node[anchor=north west,font=\fontsize{6.2pt}{7.6pt}\selectfont,text=phaseblue,align=left,inner sep=0pt]
    at (1.28,4.66)
    {\textbf{Counterflow winding}\\[-0.3pt]
     \(\mu(E_i)\ge p,\; I_L \ge a L\)\\[-0.3pt]
     \(0 < I_L + J_L \le C\ee^{-L}\)};

  \node[anchor=center,font=\fontsize{6.1pt}{7.2pt}\selectfont,text=counterred,inner sep=0pt]
    at (2.82,2.92) {Uniform in \(0 < r \le R(s)\)};

  \node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=subgray,align=left,inner sep=0pt]
    at (4.68,4.40) {Envelope\\[-0.5pt]\(r = R(s)\)};

  \node[anchor=east,font=\fontsize{6.0pt}{7.2pt}\selectfont\itshape,text=subgray,align=right,inner sep=0pt]
    at (6.46,3.05) {Mott--SF\\[-0.5pt]crossover};

  \draw[phaseblue,line width=0.95pt] (1.42,1.90) -- (1.86,1.90);
  \node[anchor=west,font=\fontsize{6.2pt}{7.1pt}\selectfont,inner sep=0pt]
    at (1.96,1.90) {\(s = s_0\)};
  \draw[phaseblue,densely dashed,line width=0.95pt] (1.42,1.56) -- (1.86,1.56);
  \node[anchor=west,font=\fontsize{6.2pt}{7.1pt}\selectfont,inner sep=0pt]
    at (1.96,1.56) {\(r = R(s)\)};
  \draw[counterred,line width=1.1pt] (1.42,1.22) -- (1.86,1.22);
  \fill[counterred] (1.64,1.22) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.2pt}{7.1pt}\selectfont,inner sep=0pt]
    at (1.96,1.22) {Fixed \(s\), \(L \ge L_0(s)\)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (7.65,5.25);
\fill[white] (1.15,3.38) circle (1.85pt);
\draw[counterred,line width=0.85pt] (1.15,3.38) circle (1.85pt);
\foreach \tx in {1.15,2.775,4.40,6.025,7.65} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.25) -- (\tx,5.13);
}
\foreach \tx in {1.9625,3.5875,5.2125,6.8375} {
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.25) -- (\tx,5.18);
}
\foreach \ty in {0.95,2.45,3.38,5.25} {
  \draw[black,line width=0.55pt] (1.15,\ty) -- (1.27,\ty);
  \draw[black,line width=0.55pt] (7.65,\ty) -- (7.53,\ty);
}
\foreach \ty in {1.70,2.915,4.315} {
  \draw[black,line width=0.4pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.4pt] (7.65,\ty) -- (7.58,\ty);
}
\node[below=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize,text=phaseblue] at (4.52,0.95) {\(R(s)\)};
\node[font=\footnotesize] at (4.40,0.28) {Hopping ratio \(r = t/U\)};

\node[left=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize,text=phaseblue] at (1.15,2.45) {\(s_0\)};
\node[left=2pt,font=\scriptsize,text=counterred] at (1.15,3.38) {\(s\)};
\node[rotate=90,font=\footnotesize] at (0.36,3.10) {Superexchange time \(s = 2\beta t^2/U\)};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.45,5.24) {(b)};

\draw[phaseblue,line width=1.3pt] (9.50,5.15) -- (10.00,5.15);
\fill[phaseblue] (9.68,5.08) rectangle (9.82,5.22);
\node[anchor=west,font=\fontsize{6.2pt}{7.1pt}\selectfont,text=phaseblue,inner sep=0pt]
  at (10.12,5.15) {Cycle \(\cC\) (\(W_{\cC,i} > 0\); macro.\ on \(E_i\))};

\draw[counterred,densely dashed,line width=1.25pt] (9.50,4.82) -- (10.00,4.82);
\fill[white] (9.75,4.82) circle (1.8pt);
\draw[counterred,line width=0.8pt] (9.75,4.82) circle (1.8pt);
\node[anchor=west,font=\fontsize{6.2pt}{7.1pt}\selectfont,text=counterred,inner sep=0pt]
  at (10.12,4.82) {Partner \(\cD\): \(\sum_{\cD\ne\cC} W_{\cD,i} = -W_{\cC,i}\)};

\draw[subgray!45,densely dashed,line width=0.6pt] (9.50,1.50) -- (9.50,4.20);
\draw[subgray!45,densely dashed,line width=0.6pt] (15.10,1.50) -- (15.10,4.20);
\node[above=2pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=subgray] at (9.50,4.20) {\(0\)};
\node[above=2pt,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=subgray] at (15.10,4.20) {\(L \equiv 0\)};

\draw[subgray!65,line width=0.55pt] (9.28,1.50) -- (15.32,1.50);
\draw[subgray!65,line width=0.55pt] (9.28,4.20) -- (15.32,4.20);
\draw[black,->,line width=0.6pt] (9.02,1.50) -- (9.02,4.34);
\node[left=2pt,font=\scriptsize] at (9.02,1.50) {\(0\)};
\node[left=2pt,font=\scriptsize] at (9.02,4.20) {\(\beta\)};
\node[rotate=90,font=\footnotesize] at (8.52,2.85) {Imaginary time \(\tau\)};

\foreach \gx in {10.20,11.60,13.00,14.40} {
  \draw[subgray!20,line width=0.45pt] (\gx,1.50) -- (\gx,4.20);
}

\fill[phasebluefill!80] (10.04,1.92) rectangle (11.76,2.38);
\draw[phaseblue!55,line width=0.5pt] (10.04,1.92) rectangle (11.76,2.38);
\node[anchor=south,font=\fontsize{5.8pt}{6.5pt}\selectfont,text=phaseblue,inner sep=1pt]
  at (10.90,2.44) {2-hop swap};

\draw[phaseblue,line width=1.35pt]
  (10.20,1.50) -- (10.20,2.04) -- (11.57,2.04) -- (11.57,2.26)
  -- (11.60,2.26) -- (11.60,3.20) -- (12.97,3.20) -- (12.97,3.42)
  -- (13.00,3.42) -- (13.00,4.20);
\draw[phaseblue,->,line width=1.1pt] (12.18,3.20) -- (12.46,3.20);

\draw[phaseblue,line width=1.35pt]
  (13.00,1.50) -- (13.00,2.16) -- (14.37,2.16) -- (14.37,2.38)
  -- (14.40,2.38) -- (14.40,3.36) -- (15.10,3.36);
\draw[phaseblue,->,line width=1.1pt] (14.62,3.36) -- (14.90,3.36);
\draw[phaseblue,line width=1.35pt]
  (9.50,3.36) -- (10.17,3.36) -- (10.17,3.58) -- (10.20,3.58) -- (10.20,4.20);

\draw[counterred,densely dashed,line width=1.25pt]
  (11.60,1.50) -- (11.60,2.04) -- (11.63,2.04) -- (11.63,2.26)
  -- (10.20,2.26) -- (10.20,3.36) -- (10.23,3.36) -- (10.23,3.58) -- (9.50,3.58);
\draw[counterred,->,line width=1.05pt] (9.96,3.58) -- (9.68,3.58);
\draw[counterred,densely dashed,line width=1.25pt]
  (15.10,3.58) -- (14.40,3.58) -- (14.40,4.20);

\draw[counterred,densely dashed,line width=1.25pt]
  (14.40,1.50) -- (14.40,2.16) -- (14.43,2.16) -- (14.43,2.38)
  -- (13.00,2.38) -- (13.00,3.20) -- (13.03,3.20) -- (13.03,3.42)
  -- (11.60,3.42) -- (11.60,4.20);
\draw[counterred,->,line width=1.05pt] (12.42,3.42) -- (12.14,3.42);

\foreach \bx in {10.20,13.00} {
  \fill[phaseblue] (\bx-0.08,1.42) rectangle (\bx+0.08,1.58);
  \fill[phaseblue] (\bx-0.08,4.12) rectangle (\bx+0.08,4.28);
}
\foreach \rx in {11.60,14.40} {
  \fill[white] (\rx,1.50) circle (2.1pt);
  \draw[counterred,line width=0.85pt] (\rx,1.50) circle (2.1pt);
  \fill[white] (\rx,4.20) circle (2.1pt);
  \draw[counterred,line width=0.85pt] (\rx,4.20) circle (2.1pt);
}

\node[font=\fontsize{6.3pt}{7.1pt}\selectfont,text=phaseblue] at (10.20,1.16) {\(P \subseteq \cC\)};
\node[font=\fontsize{6.3pt}{7.1pt}\selectfont,text=counterred] at (14.40,1.16) {\(\cD\)};
\node[font=\fontsize{6.3pt}{7.1pt}\selectfont,text=subgray] at (12.30,0.74) {Exact neutrality: \(W_1 = W_2 = W_3 = 0\)};
\node[font=\footnotesize] at (12.30,0.28) {Periodic torus coordinate \(x_i\)};
\end{tikzpicture}
\caption{Main regime and neutral counterflow mechanism in the three-dimensional unit-filling Bose--Hubbard model~\eqref{eq:intro-Hphys}.
\textbf{(a)} Certified region in the \((r, s)\) plane, where \(r = t/U\) and \(s = 2\beta t^2/U\) (\(\beta U = s/(2r^2)\)). For every \(s \ge s_0 \ge 2048\), a single set of \(s\)-dependent thresholds \((R, \delta, b, p, L_0)\) applies uniformly along the entire half-open segment \(0 < r \le R(s)\) (open circle at \(r = 0\), filled dot at \(r = R(s)\)) and for all integers \(L \ge L_0(s)\) (Theorem~\ref{thm:joint}). Both the dashed existential envelope \(r = R(s)\) and the dotted Mott--SF crossover curve are schematic; the white exterior lies outside the proved regime.
\textbf{(b)} Four-site unit-filling periodic schematic of neutral counterflow driven by nearest-neighbor two-hop superexchange swaps (each brief vertical overlap at a site is a virtual doublon): a cycle \(\cC\) (solid blue, exchanging the positions of prescribed labels \(P\), squares) winds rightward across the periodic seam \(L \equiv 0\) (\(W_{\cC,i} = +1\)), while the partner cycle \(\cD\) (dashed red, open circles) winds leftward (\(W_{\cD,i} = -1\)) so that total winding vanishes identically (\(W_i = 0\)), illustrating the macroscopic \(\abs{W_{\cC,i}} \ge b\sqrt{L}\) counterflow mechanism on \(E_i\) and \(F_+(P)\).}
\label{fig:overview}
\end{figure}

\subsection{Main theorems}\label{subsec:main-results}

Fix an integer side length \(L \ge 1\) and set \(V = L^3\). On \(\Lambda_L = (\Z/L\Z)^3\), each site carries six oriented nearest-neighbor edge labels; for \(L \ge 3\), these coincide bijectively with ordered nearest-neighbor pairs at periodic \(\ell^1\) distance \(\dist(x,y) = 1\). Let \(\cO_L = \{n : \Lambda_L \to \Nat \mid \sum_{x\in\Lambda_L} n_x = V\}\) denote the canonical occupation basis without local capacity cap, and let \(\Hphys\) and \(\Hphys^{(i)}(\varphi)\) be the untwisted and Peierls-twisted Hamiltonians on \(\ell^2(\cO_L)\) (Section~\ref{sec:measures}). For any \(U > 0\), \(t \ge 0\), and \(\beta > 0\), the continuous-time canonical labeled path-integral Gibbs measure \(\mu = \mu_{L,U,t,\beta}\) lives on the space \(\Omega_L^{\mathrm{time}}\) of pairs \((\pi, u)\), where \(\pi = (\sigma, x, v)\) consists of a closing permutation \(\sigma \in S_V\), an initial labeled configuration \(x \in \Lambda_L^V\), and a finite list \(v\) of \(n = \abs{v}\) real single-particle hops, and \(u = (u_1,\dots,u_n) \in \R^n\) records the ordered remaining hop times \(\beta > u_1 > \dots > u_n > 0\) (so \(\beta - u_j\) is the elapsed imaginary time of hop \(j\)).

For each cycle \(\cC \in \mathrm{cycles}(\sigma)\) (including fixed points) and each axis \(i \in \{1,2,3\}\), let \(\Delta_i(j)\) be the sum of signed microscopic steps along axis \(i\) taken by particle label \(j\), and set
\begin{equation}\label{eq:intro-turns}
  W_{\cC,i} := \frac{1}{L}\sum_{j\in\cC} \Delta_i(j),
  \qquad
  W_i := \sum_{\cC \in \mathrm{cycles}(\sigma)} W_{\cC,i}.
\end{equation}
On the positive-density support of \(\mu\), every \(W_{\cC,i}\) and \(W_i\) is an exact integer (Theorem~\ref{thm:timed-law}). Define the full and macroscopic-restricted self and cross observables, together with the per-cycle absolute cancellation residual:
\begin{align}
  S_i &:= \sum_{\cC} W_{\cC,i}^2,
  & D^{\mathrm{off}}_i &:= \sum_{\cC}\sum_{\cD\ne\cC} W_{\cC,i} W_{\cD,i}, \label{eq:intro-SD}\\
  S_{\delta,i} &:= \sum_{\abs{\cC} \ge \delta L^3} W_{\cC,i}^2,
  & D^{\mathrm{off}}_{\delta,i} &:= \sum_{\abs{\cC} \ge \delta L^3}\sum_{\cD\ne\cC} W_{\cC,i} W_{\cD,i}, \label{eq:intro-SD-macro}\\
  R_{\mathrm{res},i} &:= \sum_{\cC} \biggl\lvert W_{\cC,i}^2 + \sum_{\cD\ne\cC} W_{\cC,i} W_{\cD,i}\biggr\rvert
  = \abs{W_i}\sum_{\cC} \abs{W_{\cC,i}}, \label{eq:intro-res}
\end{align}
and denote their expectations under \(\mu\) by \(I_L := \E[S_i]\), \(J_L := \E[D^{\mathrm{off}}_i]\), \(X_L := \E[S_{\delta,i}]\), and \(Y_L := \E[D^{\mathrm{off}}_{\delta,i}]\). Let
\begin{equation}\label{eq:intro-events}
\begin{aligned}
  N_0 &:= \{W_1 = W_2 = W_3 = 0\}, \\
  E_i &:= \bigl\{W_1 = W_2 = W_3 = 0,\; \exists\,\cC \in \mathrm{cycles}(\sigma) :
    \abs{\cC} \ge \delta L^3,\; \abs{W_{\cC,i}} \ge b\sqrt{L}\bigr\}, \\
  F_u(P) &:= \bigl\{W_1 = W_2 = W_3 = 0,\; \exists\,\cC \in \mathrm{cycles}(\sigma) :
    P \subseteq \cC,\; \abs{\cC} \ge \delta L^3,\; u\,W_{\cC,i} \ge b\sqrt{L}\bigr\},
\end{aligned}
\end{equation}
for a finite set of particle labels \(P \subseteq \{0,\dots,V-1\}\) and sign \(u \in \{+1,-1\}\), writing \(F_+(P) := F_{+1}(P)\) and \(F_-(P) := F_{-1}(P)\). (Note that whenever \(b > 0\) and \(L \ge 1\), every history in \(E_i\) automatically has an opposite-sign partner cycle \(\cD \ne \cC\) with \(W_{\cC,i} W_{\cD,i} < 0\) and \(\sum_{\cD\ne\cC} W_{\cD,i} = -W_{\cC,i}\), so \(E_i\) coincides with the intersection of macroscopic \(\sqrt{L}\)-winding and neutral opposition.)

Finally, for \(L \ge 2\) let \(P_{2,L} := \E[\sum_{j=0}^{V-1} (\abs{\cC(j)} - 1)/(V(V-1))]\) be the probability that two distinct uniformly sampled particle labels in \(\{0,\dots,V-1\}\) share a cycle (with \(P_{2,1} := 0\)). We say that the Mott coexistence property \(\mathcal{M}(U,s,r)\) holds at fixed couplings \((U, t = U r, \beta = s/(2 U r^2))\) if, for all \(L \ge 3\) and all axes \(i\), the finite-volume identities hold, \(\liminf_{L\to\infty} P_{2,L} > 0\), \(\norm{G_L}_{\ell^2\to\ell^2} \le B_0\) uniformly in \(L\) (hence \(\norm{G_L}/L^3 \to 0\)), and there exist \(D_0, d_0 > 0\) independent of \(L\) such that \(\abs{G_L(x,y)} \le D_0 \ee^{-d_0\,\dist(x,y)}\) and \(0 \le \Upsilon_{i,L} \le D_0 \ee^{-d_0 L}\).

Our unified flagship theorem combines all observables under one shared set of thresholds.

\begin{theorem}[Unified macroscopic per-cycle winding and exponential counterflow cancellation]\label{thm:joint}
Consider the three-dimensional canonical Bose--Hubbard model~\eqref{eq:intro-Hphys} at unit filling \(N = V = L^3\). There exist universal constants \(C > 0\) and \(s_0 \ge 2048\) such that for every real number \(s \ge s_0\), there exist \(R, \delta, b, p > 0\) and an integer \(L_0 \ge 3\) (all depending only on \(s\), independent of \(r\), \(U\), and \(L\)) such that simultaneously for every integer \(L \ge L_0\), all physical parameters \(U, t, \beta > 0\) with \(2\beta t^2/U = s\) and \(t/U \le R\), and all three axes \(i \in \{1,2,3\}\), setting \(a := p b^2 > 0\) on the continuous-time Gibbs probability space \((\Omega_L^{\mathrm{time}}, \mu)\):
\begin{enumerate}
  \item \emph{Coexistence and neutrality.} \(\beta = s/(2 U r^2)\) with \(r = t/U\), the Mott coexistence property \(\mathcal{M}(U, s, r)\) holds, \(\delta L^3/2 \ge 1\), and the non-neutral probability obeys \(\mu(N_0^c) \le 3 C\ee^{-L}\).
  \item \emph{Volume-independent neutral macroscopic winding.} The set \(E_i\) is measurable and satisfies \(\mu(E_i) \ge p > 0\). On every history in \(E_i\), \(W_1 = W_2 = W_3 = 0\) and there exists a cycle \(\cC\) with \(\abs{\cC} \ge \delta L^3\), \(\abs{W_{\cC,i}} \ge b\sqrt{L}\), exact compensation \(\sum_{\cD\ne\cC} W_{\cD,i} = -W_{\cC,i}\), and an opposite-sign partner cycle \(\cD \ne \cC\) with \(W_{\cC,i} W_{\cD,i} < 0\).
  \item \emph{Macroscopic self-winding and exact neutral cancellation.} Writing \(Q_{\delta,i} := \int_{E_i} S_{\delta,i}\,d\mu\),
  \begin{equation}\label{eq:joint-macro}
    a L \le Q_{\delta,i} \le X_L \le I_L,
    \qquad
    \int_{E_i} D^{\mathrm{off}}_{\delta,i}\,d\mu = -Q_{\delta,i},
    \qquad
    \frac{I_L}{L} \ge a.
  \end{equation}
  \item \emph{Per-cycle absolute residual and both exponential cancellation ratios.} The total free energy \(F_{i,L}\) is twice differentiable at \(\varphi = 0\) with \(F_{i,L}'(0) = 0\), \(I_L + J_L = \E[W_i^2] = \beta F_{i,L}''(0) = \beta L\,\Upsilon_{i,L}\), and
  \begin{align}
    0 < I_L + J_L &\le C \ee^{-L}, &
    \frac{J_L}{L} &\le -\frac{a}{2}, &
    0 < 1 + \frac{J_L}{I_L} &\le \frac{C\ee^{-L}}{a L}, \label{eq:joint-full-cancel}\\
    \abs{X_L + Y_L} \le \E\bigl[R_{\mathrm{res},i}\bigr] &\le \ee^{-L/2}, &
    \frac{Y_L}{L} &\le -\frac{a}{2}, &
    \biggl\lvert 1 + \frac{Y_L}{X_L}\biggr\rvert &\le \frac{\ee^{-L/2}}{a L}. \label{eq:joint-macro-cancel}
  \end{align}
  \item \emph{Prescribed particle labels and exact sign symmetry.} For every subset \(P \subseteq \{0,\dots,V-1\}\) of distinct particle labels with \(\abs{P} \le \delta L^3/2\),
  \begin{equation}\label{eq:joint-tags}
    \mu\bigl(F_+(P)\bigr) = \mu\bigl(F_-(P)\bigr) \ge \frac{p}{2}\biggl(\frac{\delta}{2}\biggr)^{\abs{P}}.
  \end{equation}
\end{enumerate}
\end{theorem}

For any fixed number \(k \ge 1\) of prescribed labels, \(F_+(P)\) and \(F_-(P)\) are disjoint because every label in \(P\) belongs to a unique cycle. Combining this with Theorem~\ref{thm:joint} yields a volume-uniform conditional winding law without conditioning on winding or neutrality.

\begin{corollary}[Fixed prescribed labels and conditional macroscopic winding]\label{cor:fixed-tags}
There exists \(s_0 \ge 2048\) such that for every \(s \ge s_0\) there exist \(R, \delta, b > 0\) such that for every positive integer \(k \ge 1\), there exist \(p_k > 0\) and an integer \(L_0 \ge 3\) with the following property: for every integer \(L \ge L_0\) (ensuring \(k \le L^3\)), all physical couplings \(U, t, \beta > 0\) with \(2\beta t^2/U = s\) and \(t/U \le R\), every axis \(i \in \{1,2,3\}\), and every \(k\)-element label subset \(P \subseteq \{0,\dots,V-1\}\), letting \(G(P) := \{\exists\,\cC : P \subseteq \cC,\;\abs{\cC} \ge \delta L^3\}\) and \(\nu := \mu(\,\cdot \mid G(P))\), the sets \(F_+(P)\) and \(F_-(P)\) are measurable and disjoint, \(\mu(G(P)) \ge 2 p_k\), and
\begin{equation}\label{eq:cor-cond}
  \mu\bigl(F_+(P)\bigr) = \mu\bigl(F_-(P)\bigr) \ge p_k,
  \qquad
  \nu\bigl(F_+(P)\bigr) = \nu\bigl(F_-(P)\bigr) \ge p_k,
  \qquad
  \nu\bigl(F_+(P) \cup F_-(P)\bigr) \ge 2 p_k.
\end{equation}
\end{corollary}

At any fixed physical parameters in the proved regime, letting \(L \to \infty\) along all integers gives the thermodynamic limits:

\begin{corollary}[Fixed-parameter thermodynamic limits]\label{cor:limits}
Under the thresholds of Theorem~\ref{thm:joint}, fix \(s \ge s_0\), \(U > 0\), \(t > 0\) with \(r = t/U \le R(s)\), and \(\beta = s U/(2 t^2)\). Then along all integers \(L \to \infty\) and for every axis \(i \in \{1,2,3\}\) (with extremal limits taken in the extended reals \(\overline{\R} = [-\infty,+\infty]\)),
\begin{equation}\label{eq:cor-limits}
  \liminf_{L\to\infty} \frac{I_L}{L} > 0,
  \qquad
  \limsup_{L\to\infty} \frac{J_L}{L} < 0,
  \qquad
  \lim_{L\to\infty} (I_L + J_L) = 0,
  \qquad
  \lim_{L\to\infty} \frac{J_L}{I_L} = -1.
\end{equation}
\end{corollary}

\begin{remark}[Scope and limitations]\label{rem:scope}
First, the thresholds \(R, \delta, b, p, L_0\) in Theorem~\ref{thm:joint} depend only on \(s\) and hold \emph{uniformly} over the entire strong-coupling interval \(0 < r \le R(s)\); in particular, \(L_0(s)\) does not diverge as \(r \downarrow 0\), and the ratio convergence \(J_L/I_L \to -1\) is itself uniform in \(r \in (0, R(s)]\). Second, to keep the claims transparent, we note what is \emph{not} proved here: (1) all thresholds \(s_0, R, \delta, b, p, L_0\) are existential and not numerically optimized; (2) Corollary~\ref{cor:limits} does not assert an \(O(L)\) upper bound on \(I_L\) or existence of \(\lim_{L\to\infty}(I_L/L)\) (the ratios \(J_L/I_L \to -1\) and \(Y_L/X_L \to -1\) hold unconditionally without assuming a finite limit); (3) the axis \(i\) is fixed before choosing the witnessing cycle \(\cC\), and we do not assert that \(\cC\) is the unique longest cycle, winds simultaneously along all three axes, or has a macroscopic partner cycle \(\cD\); (4) in~\eqref{eq:joint-tags}--\eqref{eq:cor-cond}, the initial site positions are averaged over the canonical Gibbs measure rather than pinned to fixed lattice sites; and (5) no Poisson--Dirichlet ranked cycle law, zero-temperature spectral gap, positive-temperature compressibility bound, or optical Drude weight is proved.
\end{remark}

\subsection{Relation to earlier work}\label{subsec:background}

The link between Feynman permutation cycles, condensation, and winding in the continuum ideal and weakly interacting Bose gases was developed by Feynman~\cite{Feynman1953}, Pollock and Ceperley~\cite{Pollock1987}, S\"ut\H{o}~\cite{Suto1993,Suto2002}, Ceperley~\cite{Ceperley1995}, Holzmann and Krauth~\cite{Holzmann1999}, and Chevallier and Krauth~\cite{Chevallier2007}. In the ideal Bose gas, conditioned on the cycle decomposition, distinct cycle windings have vanishing mixed second moments~\cite{Holzmann1999}, locking equilibrium superfluid stiffness to the intra-cycle winding variance \(I_L\). On the lattice, the Bose--Hubbard model~\cite{Fisher1989,Jaksch1998} realizes a strong-coupling Mott insulator~\cite{Greiner2002} whose phase boundary has been determined by strong-coupling expansions~\cite{Freericks1996} and three-dimensional quantum Monte Carlo~\cite{Capogrosso2007}; at unit filling, atomic-limit doublon--holon excitations cost energy \(U\), while virtual two-hop processes mediate neutral exchange at scale \(2 t^2/U\), an effect studied extensively for two-component spin superexchange and counterflow superfluidity~\cite{Kuklov2003,Duan2003,Trotzky2008}.

For single-component bosons, Ceperley and Bernu~\cite{Ceperley2004} discussed local ring exchanges carrying zero net winding in solid \(^{4}\mathrm{He}\), and Ueltschi~\cite{Ueltschi2006,UeltschiCycles2006} argued heuristically that a Bose crystal can exhibit a positive density of particles in infinite Feynman cycles without off-diagonal long-range order. Building on loop representations~\cite{Toth1993,Ueltschi2013}, numerical studies of three-dimensional random interchange~\cite{Barp2015}, and recent progress on infinite and macroscopic cycles in random interchange and the quantum Heisenberg ferromagnet~\cite{Elboim2024,OpenAI2026,SauersML2026,Misaki34D,Misaki2D}, the companion work~\cite{MisakiMottCycles} proved unconditionally that macroscopic cycles (\(\liminf P_{2,L} > 0\)) coexist with exponential decay of \(G_L(x,y)\) in \(\dist(x,y)\) and exponentially small \(\Upsilon_{i,L}\) in the three-dimensional canonical Bose--Hubbard model~\eqref{eq:intro-Hphys}.

Proving that those macroscopic cycles \emph{themselves} wind at scale \(\Omega(\sqrt{L})\) with volume-independent probability while canceling to exponential precision requires overcoming four obstacles absent from~\cite{MisakiMottCycles}:
\begin{enumerate}
  \item \emph{Separating self and cross winding in continuous time.} The total winding variance \(\E[W_i^2]\) comes directly from a Peierls twist, whereas the intra-cycle moment \(I_L = \E[\sum_{\cC} W_{\cC,i}^2]\) and size-filtered moment \(X_L = \E[S_{\delta,i}]\) are nonlinear functions of the cycle partition. We construct the continuous-time real-timestamp measure \(\mu\) directly and transfer discrete-mesh cycle observables via \(3\times 3\) additive matrix representations (quadratic jets weighted by conjugacy-invariant functions \(g(\sigma)\), and quadratic jets or trigonometric waves weighted by cycle-size cutoffs).
  \item \emph{Obtaining \(r\)-uniform lower and upper bounds simultaneously.} As \(r \downarrow 0\) at fixed \(s\), the inverse temperature \(B = s/(2r^2)\) diverges. Both the local single-cycle dominance in macroscopic boxes (which must avoid Poisson--Dirichlet assumptions and \(r^{-1}\)-dependent volume thresholds) and the canonical sector projection plus real-tilt upper bound on \(I_L + J_L\) must be upgraded to be completely uniform in \(r \in (0, R(s)]\).
  \item \emph{Filtering out short cycles and ruling out rare-event concentration.} A lower bound \(I_L \ge a L\) on all cycles does not rule out winding concentrated on short cycles, and even a macroscopic-only moment bound \(\E[S_{\delta,i}] \ge a L\) does not rule out rare-event concentration (such as winding of order \(L^2\) with probability \(O(L^{-3})\), or winding of order \(L\) with probability \(O(L^{-1})\)). We overcome the first obstacle via a size-filtered finite-circuit variational probe and hierarchical defect-path cost accounting, and the second via a fourth-moment split-resistance inequality \([Y^4]_2 \le 6 H_T E_T\) paired with a dyadic bounded response \(F_{d_{\mathrm{scale}}}(w) = \sqrt{d_{\mathrm{scale}}}\,w/(d_{\mathrm{scale}} + w^2)\).
  \item \emph{Isolating exact all-axis neutrality and prescribed labels.} Converting an exponential upper bound on \(I_L + J_L\) into exact pointwise cancellation on a neutral event and bounding the per-cycle absolute residual \(R_{\mathrm{res},i}\) require a real-hop exponential moment that ignores diagonal waiting steps, followed by canonical relabeling and three-axis spatial reflection invariance.
\end{enumerate}

\subsection{Organization}\label{subsec:org}

Section~\ref{sec:measures} constructs the discrete, Duhamel, and real-timestamp continuous-time measures, proves the twist curvature identity, full winding support, and the matrix-recorder mesh limits. Section~\ref{sec:switch} proves the switch-flipping Dirichlet energy identity, \(r\)-uniform local single-cycle dominance, periodic chart-chain relay, and defective-grid discrete Stokes resistance bound yielding \(I_{G_\xi} \ge a L\). Section~\ref{sec:cancel} establishes the temperature-uniform canonical projection, real-tilt \(r^2\) prefactor extraction, real-hop exponential moment, and exact neutral opposition. Section~\ref{sec:macro} proves the macroscopic-cycle-only self-winding moment, the fourth-moment split-resistance inequality, the dyadic bounded-response bound, and trigonometric continuous-time transfer to obtain the volume-independent probability \(\mu(M_{\delta,b,i}) \ge p\). Section~\ref{sec:tags} intersects with exact all-axis neutrality, bounds per-cycle absolute residuals, proves the prescribed-label signed bounds via reflection and iterative inclusion, assembles Theorem~\ref{thm:joint} and Corollaries~\ref{cor:fixed-tags}--\ref{cor:limits}, and summarizes exact finite-volume rational checks. Section~\ref{sec:discussion} discusses physical implications and open problems. The standalone Lean~4.36.0 formalization \code{mott-winding-lean} is publicly available on GitHub (\url{https://github.com/takkyu2/mott-winding-lean}) and archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25613873}); Appendix~\ref{app:verification} provides a complete concordance mapping every theorem and proof stage to its Lean modules and declarations and records the local dual-kernel verification.

\section{Path-Integral Measures and Additive Recorders}\label{sec:measures}

We first construct the exact finite-volume canonical path-integral ensembles for~\eqref{eq:intro-Hphys} in three equivalent forms (uniformized discrete histories, pure-hop Duhamel sequences, and real-timestamp histories), verify the Pollock--Ceperley cycle decomposition and full integer-winding support, and develop the \(3\times 3\) additive matrix recorders used to transfer cycle observables from discrete-time spacetime routing configurations to continuous time.

\needspace{7\baselineskip}
\subsection{Microscopic model and Duhamel paths}\label{subsec:duhamel}

Fix \(L \ge 1\), set \(V = L^3\), and write \(\Lambda_L = (\Z/L\Z)^3\) with six oriented nearest-neighbor edge labels \(e \in \mathcal{E}_L\) per site: each edge \(e = (x, i, \mathrm{dir})\) specifies a base site \(x\), coordinate axis \(i \in \{1,2,3\}\), and orientation \(\mathrm{dir} \in \{+1,-1\}\), with source \(\mathrm{src}(e)\), destination \(\mathrm{dst}(e)\), signed step \(\mathrm{step}_i(e) \in \{-1,0,+1\}\), and periodic seam crossing \(\chi_i^{\mathrm{seam}}(e) = \mathrm{step}_i(e)\,\ind{x_i = L - 1}\). Thus \(\abs{\mathcal{E}_L} = 6 L^3\) for all \(L \ge 1\); for \(L \ge 3\), \(\dist(x,y) = 1\) holds if and only if there is a unique \(e \in \mathcal{E}_L\) with \(\mathrm{src}(e) = x\) and \(\mathrm{dst}(e) = y\), whereas at \(L = 2\) two labels connect each ordered neighboring pair and at \(L = 1\) all six labels are self-hops.

Let \(\cO_L = \{n : \Lambda_L \to \Nat \mid \sum_{y\in\Lambda_L} n_y = V\}\) be the full canonical occupation basis with no capacity cap (for every \(x \in \Lambda_L\), the configuration piling all \(V\) bosons onto \(x\) belongs to \(\cO_L\)), and let \(\Lambda_L^V\) be the labeled configuration space with occupation map \(\mathrm{occ}(x)_y = \abs{\{j : x_j = y\}}\). Define the on-site potential
\begin{equation}\label{eq:potential}
  V_0(u) := \sum_{y\in\Lambda_L} \frac{u_y(u_y - 1)}{2},
  \qquad u \in \cO_L,
\end{equation}
and write \(V_0(x) := V_0(\mathrm{occ}(x))\) for \(x \in \Lambda_L^V\). With \(r = t/U\) and \(B = \beta U\), the physical untwisted Hamiltonian \(\Hphys\) and Peierls-twisted Hamiltonian \(\Hphys^{(i)}(\varphi)\) on \(\ell^2(\cO_L)\) satisfy \(\Hphys = U H_L(r)\) and \(\Hphys^{(i)}(\varphi) = U H_L^{(i)}(r,\varphi)\), where \(H_L^{(i)}(r,\varphi) = \mathrm{diag}(V_0) - r\sum_{e\in\mathcal{E}_L} \ee^{\ii(\varphi/L)\,\mathrm{step}_i(e)} b_{\mathrm{dst}(e)}^\dagger b_{\mathrm{src}(e)}\) is Hermitian for all \(\varphi \in \R\). On \(\Lambda_L^V\), the labeled Hamiltonian \(\Hlab(r) = \mathrm{diag}(V_0) - r\sum_{e\in\mathcal{E}_L} M_e\) sums the single-particle hopping operator \(M_e\) over all \(6 L^3\) oriented edge labels (which is strictly off-diagonal for \(L \ge 2\), while at \(L = 1\) the six self-hops shift the diagonal to \(V_0(x) - 6r\)). Closing by a fixed permutation \(\sigma \in S_V\) defines the inserted trace \(\sum_{x\in\Lambda_L^V} (\ee^{-B\Hlab(r)})_{x,\,x\circ\sigma}\); averaging over all \(\sigma \in S_V\) with weight \(1/V!\) recovers the canonical partition function \(Z_L(r,B) = \Tr\,\ee^{-\beta \Hphys} > 0\), so \(p_L(\sigma) := (V!\,Z_L)^{-1}\sum_{x\in\Lambda_L^V} (\ee^{-B\Hlab(r)})_{x,\,x\circ\sigma}\) defines a probability distribution on \(S_V\).

To expand \(\ee^{-B\Hlab(r)}\) as a nonnegative sum over histories, shift the diagonal by \(\lambda := B V^2 \ge B V_0(x)\). A discrete history \(\omega = (n, \sigma, x, w) \in \Omega_L^{\mathrm{disc}}\) consists of a length \(n \in \Nat\), a permutation \(\sigma \in S_V\), an initial configuration \(x \in \Lambda_L^V\), and a sequence \(w = (w_1,\dots,w_n)\) of diagonal waiting steps \(\mathrm{w}\) and labeled single-particle hops \((e, j)\). Updating \(x\) sequentially along \(w\) defines states \(x_0 = x, x_1, \dots, x_n\); when \(w\) is legal and closes as \(x_n = x \circ \sigma\), its probability mass is
\begin{equation}\label{eq:word-mass}
  \rho(\omega) = \frac{\ee^{-B V^2}}{V!\,Z_L(r,B)\,n!} \prod_{\ell=1}^n k(x_{\ell-1}, w_\ell),
\end{equation}
where \(k(y, \mathrm{w}) = B(V^2 - V_0(y)) \ge 0\) and \(k(y, (e,j)) = B r\,\ind{y_j = \mathrm{src}(e)}\), and \(\rho(\omega) = 0\) otherwise. Assigning mass \(\rho(\omega)\) to each singleton defines a discrete Borel probability measure \(\mu_{\mathrm{disc}}\) on \(\Omega_L^{\mathrm{disc}}\) with closing-permutation marginal \(p_L(\sigma)\).

Erasing all diagonal waiting steps from \(w\) defines the projection \(\Pi(\omega) = (\sigma, x, v) \in \Omega_L^{\mathrm{path}}\), where \(v\) is a finite sequence of real hops in \(\mathcal{E}_L \times \{0,\dots,V-1\}\). Writing \(x_e\) for the labeled configuration after a legal hop \(e\) and \((e, v)\) for prepending \(e\) to a hop sequence \(v\), define the physical-time Duhamel kernel \(\cD(\beta, x, v)\) recursively by
\begin{equation}\label{eq:duhamel}
  \cD(\beta, x, \varnothing) := \ee^{-\beta U V_0(x)},
  \qquad
  \cD(\beta, x, (e, v)) := \ind{e\text{ legal from }x} \int_0^\beta \ee^{-(\beta - u) U V_0(x)}\, t\, \cD(u, x_e, v)\,du.
\end{equation}
Grouping all length-\(n\) histories whose non-waiting subsequence equals \(v\) (the labeled analogue of summing over diagonal insertions in the stochastic series expansion~\cite[Eq.~(27)]{Sandvik1997}) and stripping out the factor \(\beta^n\) (i.e.\ using the physical rate weights \(k/\beta\)) gives coefficients \(c_n(x,v)\) initialized by \(c_0(x,v) = \ind{v = \varnothing}\) and obeying
\[
  c_{n+1}(x, (e, v)) = \eta_x c_n(x, (e, v)) + t\,\ind{e\text{ legal}}\,c_n(x_e, v),
\]
where \(\eta_x = U(V^2 - V_0(x))\) and \(\abs{c_n(x,v)} \le (U V^2 + t)^n\). Differentiating the convergent series \(\ee^{-\beta U V_0(x) - u\eta_x}\sum_{n=0}^\infty c_n(x,v) u^n/n!\) termwise cancels the waiting shift \(\eta_x\) and recovers \(\cD(\beta,x,v)\) by induction on \(\abs{v}\). Letting \(x_{\mathrm{fin}}(x, v)\) denote the configuration reached after applying \(v\) to \(x\), the mass \(m(\sigma, x, v) := \ind{x_{\mathrm{fin}}(x,v) = x\circ\sigma}\,\cD(\beta, x, v)/(V!\,Z_L)\) therefore matches the exact \(\mu_{\mathrm{disc}}\)-mass of the fiber \(\{\omega : \Pi(\omega) = \pi\}\), establishing the pure-hop law for the pushforward measure \(\mu_{\mathrm{path}} := \Pi_*\mu_{\mathrm{disc}}\).

\subsection{Real-timestamp Gibbs measure and full winding support}\label{subsec:timed}

Passing to a continuous-time worldline representation~\cite{Prokofev1998} that retains both the closing permutation and the ordered hop times at canonical filling \(N = V\) (compare the lattice bosonic Feynman--Kac expansion~\cite[Sec.~2]{Fernandez2006}), let \(\Omega_L^{\mathrm{time}} := \bigsqcup_{\pi = (\sigma,x,v) \in \Omega_L^{\mathrm{path}}} \R^{\abs{v}}\) equipped with the sigma-finite reference measure \(\nu_L\) that places \(\abs{v}\)-dimensional Lebesgue measure on each fiber \(\R^{\abs{v}}\) (and unit mass on \(\R^0\)). For \(z = (\pi, u) \in \Omega_L^{\mathrm{time}}\) with \(n = \abs{v}\), set \(u_0 = \beta\), \(u_{n+1} = 0\), and let \(x_j\) be the labeled configuration after the first \(j\) hops of \(v\). The continuous-time density is
\begin{equation}\label{eq:stamp-density}
  f(\pi, u) := \frac{t^n}{V!\,Z_L(t/U,\beta U)} \exp\biggl(-U \sum_{j=0}^n (u_j - u_{j+1}) V_0(x_j)\biggr)
\end{equation}
whenever \(\pi\) is legal and closed (\(x_{\mathrm{fin}}(x,v) = x\circ\sigma\)) and \(\beta > u_1 > \dots > u_n > 0\), and \(f(\pi, u) = 0\) otherwise. Define \(\mu := f\,d\nu_L\). Let \(\mathcal{A}_\beta(z)\) denote the admissibility condition that \(u\) is strictly decreasing in \((0,\beta)\), \(v\) is legal and closes to \(x\circ\sigma\), and every cycle lift \(\sum_{j\in\cC} \Delta_i(j)\) along each axis \(i\) is an integer multiple of \(L\) (with total winding \(W_i = \sum_{\cC} W_{\cC,i} \in \Z\)).

\begin{theorem}[Continuous-time Gibbs law and full support]\label{thm:timed-law}
For every integer \(L \ge 1\), every \(U > 0\), \(t \ge 0\), \(\beta > 0\), and every axis \(i \in \{1,2,3\}\):
\begin{enumerate}
  \item The density \(f\) is measurable, nonnegative, and integrates to \(1\) over \((\Omega_L^{\mathrm{time}}, \nu_L)\), with fiber integral \(\int_{\R^{\abs{v}}} f(\pi,u)\,du = m(\pi)\) for every \(\pi \in \Omega_L^{\mathrm{path}}\). Hence \(\mu\) is a probability measure pushing forward under \((\pi, u) \mapsto \pi\) to \(\mu_{\mathrm{path}}\), with exact positive-density support
  \[
    f(\pi, u) > 0 \iff \mathcal{A}_\beta(\pi, u) \;\wedge\; (t > 0 \;\vee\; v = \varnothing),
  \]
  so \(\mathcal{A}_\beta(z)\) holds \(\mu\)-almost surely. All observables \(S_i\), \(D^{\mathrm{off}}_i\), \(\sum_{\cC\ne\cD}\abs{W_{\cC,i} W_{\cD,i}}\), \(W_i^2\), and \(\exp(a\sum_{\cC}\abs{W_{\cC,i}})\) (for every \(a \in \R\)) are \(\mu\)-integrable, their expectations agree across \(\mu\), \(\mu_{\mathrm{path}}\), and \(\mu_{\mathrm{disc}}\), and for every \(\varphi \in \R\),
  \begin{equation}\label{eq:character}
    \int_{\Omega_L^{\mathrm{time}}} \prod_{\cC \in \mathrm{cycles}(\sigma)} \ee^{\ii \varphi W_{\cC,i}}\,d\mu
    = \frac{\Tr\,\ee^{-\beta \Hphys^{(i)}(\varphi)}}{Z_L(t/U,\beta U)} \in (0,\infty).
  \end{equation}
  Moreover, \(F_{i,L}(\varphi) = -\beta^{-1}\log \operatorname{Re}\Tr\,\ee^{-\beta\Hphys^{(i)}(\varphi)}\) is twice differentiable at \(\varphi = 0\) with \(F_{i,L}'(0) = 0\) and
  \begin{equation}\label{eq:curvature}
    I_L + J_L = \E\bigl[W_i^2\bigr] = \beta F_{i,L}''(0) = \beta L\,\Upsilon_{i,L}.
  \end{equation}
  \item Whenever \(t > 0\), for every initial configuration \(x \in \Lambda_L^V\), every permutation \(\sigma \in S_V\), and every prescribed assignment of integer winding vectors \(k : \mathrm{cycles}(\sigma) \to \Z^3\), the event that a history starts at \(x\), closes by \(\sigma\), and satisfies \(W_{\cC,i} = k(\cC)_i\) for all \(\cC\) and \(i\) has strictly positive probability. Consequently, \(I_L > 0\), \(I_L + J_L > 0\), and \(\Upsilon_{i,L} > 0\) in every finite volume, and for \(L \ge 2\) every initial configuration \(x\) admits identity-permutation positive-mass witnesses that are simultaneously neutral-opposed along all three axes as well as zero-winding neutral witnesses.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Coordinate peeling and Tonelli's theorem evaluate \(\int_{\R^{\abs{v}}} f(\pi,u)\,du = m(\pi)\) inductively from~\eqref{eq:duhamel}--\eqref{eq:stamp-density}, which immediately yields normalization, the pushforward \(\Sigma_1(\mu) = \mu_{\mathrm{path}}\), and equality of expectations across all three ensembles. On any legal closed history, the telescoping sum of signed microscopic steps along a cycle \(\cC\) cancels all endpoint coordinates modulo \(L\), proving \(\sum_{j\in\cC}\Delta_i(j) = L W_{\cC,i}\) with \(W_{\cC,i} \in \Z\) and \(\sum_{\cC}\abs{W_{\cC,i}} \le \abs{v}\). Since the total history-length distribution has finite exponential moments of every order, \(\exp(a\sum_{\cC}\abs{W_{\cC,i}})\) is integrable for all \(a \in \R\). Under the Peierls twist, each forward hop accumulates \(\ee^{\ii(\varphi/L)\mathrm{step}_i(e)}\), so multiplying over all hops of a closed history yields \(\prod_{\cC} \ee^{\ii\varphi W_{\cC,i}}\), proving~\eqref{eq:character}; dominated differentiation under the integral sign gives~\eqref{eq:curvature} (with \(F_{i,L}'(0) = 0\) by reality and positivity of the twisted trace). For part~(2), greedily reducing the sum of periodic \(\ell^1\) distances constructs a legal closed hop sequence for any \((x, \sigma)\), and appending coordinate-axis tours on one representative label per cycle realizes any target assignment \(k(\cC) \in \Z^3\) with positive Duhamel mass; for \(L \ge 2\), sending one particle around \(+L\) and a distinct particle around \(-L\) along each axis produces an identity-permutation neutral-opposed witness from any initial \(x\).
\end{proof}

\subsection{Additive matrix recorders and mesh limits}\label{subsec:recorders}

To pass per-cycle winding bounds from the discrete-time spacetime routing configurations (routing films of~\cite{MisakiMottCycles}, with \(m + 1\) macroscopic layers of width \(\Delta\tau\), total dimensionless time \(B = (m+1)\Delta\tau\), microstep \(\Delta\tau/(n+1)\), and auxiliary occupation cap \(K_{\mathrm{cap}} \ge V\)) to continuous time at fixed \((L, r, B)\), we use a unified matrix-recorder formalism. An \emph{additive recorder} is a map \(P : \R \to \R^{3\times 3}\) satisfying \(P(0) = I_3\) and \(P(x+y) = P(x)P(y)\) for all \(x, y \in \R\). Two concrete instances drive the entire proof:
\begin{equation}\label{eq:recorders}
  T(x) = \begin{pmatrix} 1 & x & x^2 \\ 0 & 1 & 2x \\ 0 & 0 & 1 \end{pmatrix},
  \qquad
  R_\omega(x) = \begin{pmatrix}
    \cos(\omega x) & \sin(\omega x) & 1 - \cos(\omega x) \\
    -\sin(\omega x) & \cos(\omega x) & \sin(\omega x) \\
    0 & 0 & 1
  \end{pmatrix},
\end{equation}
whose \((0,2)\) entries read out \(x^2\) (quadratic jet) and \(1 - \cos(\omega x) \in [0,2]\) (trigonometric wave), respectively.

Fix an initial label subset \(\cC \subseteq \{0,\dots,V-1\}\). Decorating the discrete-time layer transfer matrix on occupation-and-slot-frame states \((u, \tau) \in \cO_L \times S_V\) by multiplying each microstep amplitude by \(P(\Delta_{\cC,i})\) (where \(\Delta_{\cC,i}\) is the signed seam crossing accumulated by lines originating in \(\cC\)) and applying the slot-frame normalization \(\cF\) by destination occupation factorials factors the \((m+1)\)-layer transfer operator as \(\cF(((A_{P,\cC})^{n+1})^{m+1})\). Passing to \(n \to \infty\) yields two complementary continuous-time limit theorems:

\begin{proposition}[Class-weighted and size-cut mesh limits]\label{prop:mesh-limit}
Fix \(L \ge 3\), \(K_{\mathrm{cap}} \ge L^3\), \(m \in \Nat\), \(r \ge 0\), \(\Delta\tau \ge 0\), \(h \in \R\), and \(i \in \{1,2,3\}\), and set \(B = (m+1)\Delta\tau\).
\begin{enumerate}
  \item \emph{Conjugacy-invariant weights with quadratic winding.} For every conjugacy-invariant function \(g : S_V \to \R\), the discrete-time routing expectation of \(g(\sigma)\sum_{\cC} W_{\cC,i}^2\) is independent of \(h\) and converges as \(n \to \infty\) to the discrete-history expectation \(\sum_{\omega} \rho(\omega)\,g(\sigma)\,S_i(\omega)\). Whenever \(\Delta\tau > 0\) (so \(\beta = B/U > 0\) for any \(U > 0\)), this limit equals \(\E_{\mu}[g(\sigma) S_i]\); in particular, \(g \equiv 1\) recovers \(I_L(r,B)\), and \(g(\sigma) = \ind{\max_{\cC}\abs{\cC} > \xi V}\) recovers \(\int_{G_\xi} S_i\,d\mu\).
  \item \emph{Additive recorders with cycle-size weights.} For every additive recorder \(P\) and every cycle-size weight \(w_{\mathrm{size}} : \Nat \to \R\), the discrete-time routing expectation of \(\sum_{\cC} w_{\mathrm{size}}(\abs{\cC})\,P(W_{\cC,i})_{0,2}\) is independent of \(h\) and converges as \(n \to \infty\) to the grouped discrete-history expectation \(\sum_{\omega} \rho(\omega)\sum_{\cC} w_{\mathrm{size}}(\abs{\cC})\,P(W_{\cC,i})_{0,2}\). Whenever \(\Delta\tau > 0\) (so \(\beta > 0\)), \(w_{\mathrm{size}} \ge 0\), and \(P(x)_{0,2} \ge 0\) for all \(x \in \R\) (in particular for \(T(x)_{0,2} = x^2\), \(R_\omega(x)_{0,2} = 1 - \cos(\omega x)\), and \(w_{\mathrm{size}}(\abs{\cC}) = \ind{\abs{\cC} \ge \delta V}\)), this limit equals \(\E_{\mu}[\sum_{\cC} w_{\mathrm{size}}(\abs{\cC})\,P(W_{\cC,i})_{0,2}]\).
\end{enumerate}
\end{proposition}

\section{Switch Dirichlet Energy and Linear Self-Winding}\label{sec:switch}

We now establish the \(r\)-uniform linear lower bound \(I_{G_\xi} \ge a L\) (and hence \(I_L \ge a L\)) on the intra-cycle winding second moment. As in~\cite{MisakiMottCycles}, conditioning a discrete-time spacetime routing configuration on its occupation profile and residual wiring outside isolated two-hop round trips produces a finite family of independent fair binary switches whose outputs carry deterministic seam displacements \(\Delta(x)\). Four ingredients transform this switch circuit into a uniform linear bound on \(I_{G_\xi}\): an exact forward Dirichlet energy identity for two-cycle splittings, an \(r\)-uniform local single-cycle dominance estimate without Poisson--Dirichlet assumptions, a periodic chart-chain relay across arbitrary integer \(L\), and a defective-grid discrete Stokes resistance bound.

\subsection{Forward Dirichlet energy on fair-switch circuits}\label{subsec:dirichlet}

Consider a finite set of wires \(\alpha\), a family of independent fair binary switches \(D\) indexed by \(\iota\) acting on disjoint input pairs, and a deterministic displacement \(\Delta : \alpha \to \R\). For a switch realization \(c \in \{0,1\}^\iota\), let \(\pi_c \in S_\alpha\) be the resulting wire permutation, with cycle set \(\mathrm{cyc}(\pi_c)\). Fix a wire subset \(\cO \subseteq \alpha\) that occurs as a single cycle for at least one realization \(c\), and fix a marked wire \(e_0 \in \cO\). Center the displacement on \(\cO\) by setting
\begin{equation}\label{eq:centered-q}
  \tilde{q}(x) := \Delta(x) - \ind{x = e_0}\sum_{y\in\cO} \Delta(y),
  \qquad x \in \alpha,
\end{equation}
so that \(\sum_{x\in\cO} \tilde{q}(x) = 0\) and \(\tilde{q}(x) = \Delta(x)\) for \(x \notin \cO\). On each switch realization \(c\), define a voltage field \(V_c(x)\) on \(\alpha\) that vanishes for \(x \notin \cO\), and on \(\cO\) equals: (i) the cumulative sum of \(\tilde{q}\) along the cycle from \(e_0\) to \(x\) (with gauge \(V_c(\pi_c(e_0)) = 0\)) if \(\cO \in \mathrm{cyc}(\pi_c)\) is a single cycle; (ii) the constant total displacement \(\sum_{y\in\cC'} \tilde{q}(y)\) on the daughter cycle \(\cC' = \cO \setminus \cC\) not containing \(e_0\) if \(\cO\) splits into exactly two cycles \(\cC \sqcup \cC'\) of \(\pi_c\) (and \(0\) on \(\cC\)); and (iii) \(0\) otherwise. Thus \(v_{\mathrm{cond}}(x) = 0\) and \(j(x) = \Delta(x)\) outside \(\cO\).

Flipping any internal switch with both inputs \((x,y)\) in \(\cO\) acts by a transposition (splitting one cycle or merging two as in random interchange~\cite[Sec.~8]{Goldschmidt2011}) and leaves the outgoing voltage difference across \((x,y)\) invariant: whenever one of the two switch realizations forms the single parent cycle \(\cO\), the flipped realization splits \(\cO\) into exactly two daughters \(\cC \sqcup \cC'\) with identical contrast; whenever neither realization forms the single parent cycle \(\cO\) (for instance, when flipping inside an existing daughter splits \(\cO\) into three cycles), the outgoing voltage difference vanishes on both sides. Writing \(p_1(\cO) := \Prob(\cO \in \mathrm{cyc}(\pi_c)) > 0\), define the conditional potential \(v_{\mathrm{cond}}(x) := \E[V_c(x)]/p_1(\cO)\), the entering current \(j(x) := v_{\mathrm{cond}}(x) + \tilde{q}(x)\), and the internal switch dissipation
\begin{equation}\label{eq:switch-energy}
  \cE(\cO, e_0) := \sum_{\text{internal switches }(x,y) \subseteq \cO} \frac{(j(x) - j(y))^2}{2}
  = \sum_{x\in\cO} \bigl(2\tilde{q}(x) v_{\mathrm{cond}}(x) + \tilde{q}(x)^2\bigr).
\end{equation}
Multiplying~\eqref{eq:switch-energy} by \(p_1(\cO)\) makes the single-cycle terms telescope to zero, leaving
\begin{equation}\label{eq:marked-id}
  p_1(\cO)\,\cE(\cO, e_0)
  = 2\,\E_{\mathrm{coins}}\bigl[\ind{\text{\(\cO\) splits into }\cC\sqcup\cC'}\, W_{\cC'}^2\bigr],
\end{equation}
namely twice the fair-coin expectation of the squared daughter displacement times the two-cycle splitting indicator.

Let \(M_{xy} := \Prob(\pi_c(x) = y \mid \pi_c(\cO) = \cO)\) be the conditional transition matrix on \(\cO\) given that \(\cO\) is closed. Because \(j\) satisfies the adjoint identity \(\sum_{x\in\cO} j(x)((I - M)\phi)(x) = \sum_{x\in\cO} \tilde{q}(x)\phi(x)\) for every \(\phi : \cO \to \R\), the forward row Poisson equation \((I - M)\phi = \tilde{q}\) links \(\cE(\cO,e_0)\) directly to the conditional Markov kernel \(M\) and to realizable cycle pairs:

\begin{theorem}[Forward Dirichlet energy and size-filtered two-cycle identity]\label{thm:dirichlet}
For every fair-switch system \(D\) acting on disjoint input pairs, wire realization \(c\), marked wire \(e_0 \in \alpha\), and cycle \(\cO = \cO_{e_0} \in \mathrm{cyc}(\pi_c)\) containing \(e_0\):
\begin{enumerate}
  \item The forward row Poisson equation \(\sum_{y\in\cO} M_{xy}(\tilde{q}(x) + \phi(y) - \phi(x)) = 0\) (\(x \in \cO\)) has a solution \(\phi\) unique up to an additive constant on \(\cO\), and every solution evaluates the forward Dirichlet energy to
  \begin{equation}\label{eq:forward-dirichlet}
    \sum_{x,y\in\cO} M_{xy}\bigl(\tilde{q}(x) + \phi(y) - \phi(x)\bigr)^2 = \cE(\cO, e_0).
  \end{equation}
  \item For any nonempty section \(E \subseteq \alpha\) of size \(N = \abs{E}\), writing \(k_{\cC} := \abs{E \cap \cC}\) and \(W_{\cC} := \sum_{x\in\cC} \Delta(x)\),
  \begin{equation}\label{eq:section-id}
    \frac{1}{N}\E_{\mathrm{coins}}\!\sum_{e_0\in E} \cE(\cO_{e_0}, e_0)
    = \frac{2}{N}\E_{\mathrm{coins}}\!\sum_{\cC} k_{\cC}
      \sum_{\substack{\cC' \ne \cC \\ \cC\cup\cC'\text{ realizable}}} W_{\cC'}^2
    \le 2\,\E_{\mathrm{coins}}\!\sum_{\cC}\biggl(1 - \frac{k_{\cC}}{N}\biggr) W_{\cC}^2,
  \end{equation}
  where \(\cC\cup\cC'\) is realizable if it occurs as a single cycle for at least one switch realization.
  \item For any \(\xi \ge 0\), letting \(F_\xi := \{\abs{E \cap \cO_{e_0}} > 2\xi N\}\) and \(G_\xi := \{\exists\,\cC : \abs{E \cap \cC} > \xi N\}\),
  \begin{equation}\label{eq:select-energy}
    \E_{\mathrm{coins}}\bigl[\ind{F_\xi}\,\cE(\cO_{e_0}, e_0)\bigr]
    \le 2\,\E_{\mathrm{coins}}\biggl[\ind{G_\xi}\sum_{\cC'} W_{\cC'}^2\biggr].
  \end{equation}
\end{enumerate}
\end{theorem}

The size-selection bound~\eqref{eq:select-energy} is proved directly at a fixed marked wire \(e_0\) before averaging over \(E\): applying the fixed-mark two-cycle identity on the subset \(F_\xi\), every two-cycle splitting \(\cO = \cC \sqcup \cC'\) with \(\abs{E \cap \cO} > 2\xi N\) forces \(\abs{E \cap \cC} > \xi N\) or \(\abs{E \cap \cC'} > \xi N\), implying \(G_\xi\) in either case.

\subsection{Uniform local single-cycle dominance}\label{subsec:local-dom}

To lower-bound the left-hand side of~\eqref{eq:select-energy} uniformly as \(r \downarrow 0\) at fixed \(s \ge s_0\), say that a lattice site is \emph{covered} by a family of cycles if it is singly occupied at time zero and its unique particle belongs to one of those cycles. We construct a preselected particle label \(a_0\) (chosen for each mesh and projected law) whose cycle covers at least fraction \(1 - \zeta\) of a uniformly chosen macroscopic box with probability \(\gamma(s) > 0\), without invoking Poisson--Dirichlet limit laws or letting the spatial volume threshold \(L_0\) depend on \(r^{-1}\).

Fix spatial radix \(b_0 = 2^g\) (\(g \ge 4096\)), base box side \(H\) chosen from the coarse imaginary-time scale \(z_s = 2^{\kappa_0}\) with \(z_s^{100000} \le s \le z_s^{100001}\), and a hierarchical box-grid layout with centered chart origin \(o = (2,2,2)\) and chart-block width \(B_{\mathrm{blk}}\) (used throughout the multiscale chart and strip arguments below). Every sufficiently large integer \(L\) admits a spatial scale \(z = b_0^{u_{\mathrm{rad}}}\) with \(2^{z^{208}} \le L\) and \(L^{12} \le 2^{z^{210}}\), and a macroscopic subcube of side in \([L/(6 b_0), L/6]\) and volume \(V_{\mathrm{sub}}\) obeying \(L^3 \le (6 b_0)^3 V_{\mathrm{sub}}\). Inside this subcube, draw a large box of side \(H z^{212}\) uniformly together with a companion small box of side \(H z^{204}\) at a chosen common offset.

Two ingredients yield uniform single-cycle dominance in macroscopic boxes:
\begin{enumerate}
  \item \emph{Arc-Gram kernel and finite merge budget.} Fix \(0 < \zeta < 1\), \(m_{\max} \ge 1\), and \(\tau > 0\) (specifically \(\tau := \zeta/(16 m_{\max})\)). Given a finite marker set \(E\), applying a random transposition changes the number of cycles meeting \(E\) with drift equal to \(2\,\ind{\text{same marked cycle}} - \ind{\text{both cycles meet }E} - \ind{\text{same marked arc}}\). Subtracting this drift from twice the same-cycle indicator produces a positive-semidefinite Gram kernel. Bounding short-arc and unmarked-cycle remainders shows that a fixed marker set \(E\) of size \(\abs{E} \le m_{\max}\) suffices to cover fraction \(1 - \zeta\) of the large box with probability at least \(1/2\). For each \(j \ge 1\), let \(\pi_j\) be the probability that some subset \(F \subseteq E\) of size at most \(j\) covers at least \(1 - \zeta\) of the large box while each marker in \(F\) covers fraction at least \(\tau\) of the companion small box; one-step transposition balance with sufficiently small error \(\eta_{\mathrm{swap}}\) yields
  \begin{equation}\label{eq:merge-step}
    \tau^2 (\pi_{j+1} - \pi_j)^2 \le m_{\max}^4 (\pi_j + \eta_{\mathrm{swap}})
    \qquad (j \ge 1).
  \end{equation}
  Iterating~\eqref{eq:merge-step} downward from \(\pi_{m_{\max}} \ge 1/2\) gives a positive lower bound on \(\pi_1\), producing a preselected label \(a_0\) whose cycle covers at least \(1 - \zeta\) of the random large box with probability \(\gamma(s) > 0\).
  \item \emph{Eliminating \(r^{-1}\)-dependence.} Two localized modifications remove all \(r^{-1}\) blow-up from the volume threshold \(L_0(s)\). First, in the upstream cut-selection and preimage-counting estimates of~\cite{MisakiMottCycles}, we allow a larger fixed pin-deletion budget \(K_{\mathrm{del}} \ge 200000 + 3v\) and restrict preimage counting of trajectories hitting time-zero absorbing anchors to \emph{coarse time-slice boundaries} rather than individual microsteps, removing the diverging number of microsteps per layer from the preimage bound. Second, local transposition tests switch automatically between labeled two-paths when \(r \ge z^{-512}\) and genuine two-hop neighbor exchanges when \(r \le z^{-512}\): in the small-\(r\) branch (\(r^2 \le u_* := z^{-1024}\)), each \(2c\)-microstep exchange block with \(1 \le c\,dt \le 2\) (summed over internal hop positions, including the intermediate doublon cost) carries weight at least \(\ee^{-4} r^2\), so summing over \(k\) blocks with \(k r^2 \ge u_*\) yields uniform block weight at least \(u_*/128\), while mean hop and energy control bounds the one-step canonical drift uniformly in \(r\).
\end{enumerate}

Let \(u_{a_0}\) denote the fraction of large-box positions in the subcube for which the cycle \(\cC_{a_0}\) covers at least \(1 - \zeta\) of the box. Averaging over box positions links \(u_{a_0}\) directly to both \(P_{2,L}\) and the size filter \(F_\xi\) of Theorem~\ref{thm:dirichlet}: setting \(\Gamma := (1 - \zeta)\gamma / (6 b_0)^3\) and \(d_{\mathrm{pair}} := \min(1, \Gamma^2/4)\),
\begin{equation}\label{eq:box-conseq}
  P_{2,L} + L^{-3} \ge \Gamma^2,
  \qquad
  P_{2,L} \le d_{\mathrm{pair}} + \Prob(G_{d_{\mathrm{pair}}}),
  \qquad
  (1 - \zeta) u_{a_0} \le \frac{\abs{\cC_{a_0}}}{V_{\mathrm{sub}}}.
\end{equation}
Thus once \(L^{-3} \le d_{\mathrm{pair}}\), both \(P_{2,L} \ge d_{\mathrm{pair}}\) and \(\Prob(G_{d_{\mathrm{pair}}}) \ge d_{\mathrm{pair}}\) hold uniformly in \(r \in (0, R(s)]\), and setting \(\xi := \Gamma/4\) yields \(\E_{\mathrm{mesh}}[\ind{\abs{\cC_{a_0}} > 2\xi V}\,u_{a_0}] \ge \gamma/2\).

\subsection{Periodic chart-chain relay and discrete Stokes resistance}\label{subsec:stokes}

To wrap the marked cycle \(\cC_{a_0}\) completely around the periodic torus for \emph{every} sufficiently large integer \(L\) without any divisibility restriction, we relay the local macroscopic-box event across \(J_* + 1\) overlapping translated coordinate charts (\(J_* := 48 b_0\) relay steps). At each step, sparse-anchor avoidance bounds the probability that all labels in an admissible test set \(T\) (disjoint from the pinned trajectories) avoid a sparse family of time-zero absorbing anchors (plus arbitrary additional pins placed on intermediate time slices) by \(\varepsilon^{\abs{T}}\), while stratified sampling and binary-tree defect extraction across scales \(b_0^{k^2 + k}\) control top-scale physical and switch failures by \(8^{-N_{\mathrm{cap}}}\), where \(N_{\mathrm{cap}}\) is the tree defect capacity. Because the cumulative chart failure budget \((4 J_* + 15)/z\) is bounded unconditionally, any history indicator \(\ind{F}\) transfers directly from the initial box to the full torus-wrapping chart-chain event \(\mathcal{B}_i\): whenever \(\E[\ind{F} u_{a_0}] \ge \eta\), raising \(L_0(s)\) yields \(\Prob(F \cap \mathcal{B}_i) \ge \eta/2\) along each axis (applied with \(\eta = \gamma/2\) and \(F = F_\xi\)).

On \(\mathcal{B}_i\), each torus site \(x\) selects a chart-independent \emph{regular marked representative} \(t_x\) in its local neighborhood whenever one exists (meaning \(t_x\) is singly occupied, its local spacetime trajectory is regular, and its time-zero wire port \(p_0(t_x)\) belongs to the marked wire cycle; otherwise \(t_x := x\)). Evaluating the entering current \(j\) from Subsection~\ref{subsec:dirichlet} at \(p_0(t_x)\) and subtracting the local periodic-seam jump \(\Delta_i^{\mathrm{chart}}(x, t_x; R)\) across chart radius \(R = \lfloor B_{\mathrm{blk}}/16 \rfloor\) defines the extended potential
\begin{equation}\label{eq:vext-def}
  v_{\mathrm{ext}}(x) := j\bigl(p_0(t_x)\bigr) - \Delta_i^{\mathrm{chart}}(x, t_x; R),
  \qquad R = \lfloor B_{\mathrm{blk}}/16 \rfloor.
\end{equation}
While the local dissipation budget \(P(x) \ge 0\) satisfies
\begin{equation}\label{eq:local-edge-sum}
  \sum_{x\in\Lambda_L} P(x) \le T_s\bigl[4(8H+1)\bigr]^3 \cE(\cO, e_0)
\end{equation}
unconditionally across the torus (where \(T_s\) depends only on \(s\) and never on \(r^{-1}\) or the time-mesh refinement), the event \(\mathcal{B}_i\) guarantees local voltage-increment control: on every safe site \(x\) outside the hierarchical defect set and every neighbor \(y\) of \(x\), the seam-shifted voltage increment obeys
\begin{equation}\label{eq:local-edge}
  \bigl(v_{\mathrm{ext}}(x) - v_{\mathrm{ext}}(y) + \seam_i(x,y)\bigr)^2 \le P(x),
\end{equation}
where \(\seam_i(x,y) \in \{-1,0,+1\}\) denotes the signed periodic-seam crossing of the directed bond \((x,y)\) along axis \(i\).

Pairing primal voltage drops against a dual test flow (the discrete electrical-network duality of the Dirichlet and Thomson principles~\cite{Doyle1984}) yields the pointwise resistance lower bound:

\begin{proposition}[Defective-grid discrete Stokes bound and uniform linear self-winding]\label{prop:stokes-self}
On the torus-wrapping chart-chain event \(\mathcal{B}_i\) along axis \(i\), define the local site weight \(w_{\mathrm{site}}(x) \in \{0,1\}\) to equal \(1\) when every site within distance \(2\) of \(x\) admits~\eqref{eq:local-edge} and \(0\) otherwise (within the strip, under this local control, every zero-weight site lies inside a hierarchical defect neighborhood). On the three-dimensional periodic strip of transverse width \(W_{\mathrm{strip}}\) (satisfying \(L \le 48 b_0 W_{\mathrm{strip}}\)), define the truncated dual height \(\psi_{\mathrm{dual}}(x)\) as the minimum weighted path cost (summing \(w_{\mathrm{site}}\)) along paths inside the strip from the bottom transverse boundary to \(x\), capped at \(\lfloor W_{\mathrm{strip}}/4\rfloor\), and then restrict \(\psi_{\mathrm{dual}}\) to each two-dimensional cross-section.
\begin{enumerate}
  \item Excising repeated visits to hierarchical defect clusters in the crossing estimate yields \(\psi_{\mathrm{dual}} = 0\) on the bottom boundary, \(\psi_{\mathrm{dual}} = \lfloor W_{\mathrm{strip}}/4\rfloor\) on the top boundary (with path-length penalty factor \(3\) and cumulative hierarchical defect diameter \(\Lambda_{\mathrm{def}}(H, b_0, n_{\mathrm{top}}) \le W_{\mathrm{strip}}/16384\)), and directed strip increments \(\psi_{\mathrm{dual}}(t) \le \psi_{\mathrm{dual}}(s) + w_{\mathrm{site}}(s)\) whenever \(\dist(s,t) \le 1\).
  \item Summing primal increments of \(v_{\mathrm{ext}} + \seam_i\) against dual increments of \(\psi_{\mathrm{dual}}\) cancels all \(v_{\mathrm{ext}}\) terms by longitudinal periodicity and transverse boundary conditions, leaving the exact seam jump \(\lfloor W_{\mathrm{strip}}/4\rfloor\). Applying Cauchy--Schwarz across each slice and summing over all \(W_{\mathrm{strip}}\) disjoint parallel slices yields pointwise on \(\mathcal{B}_i\)
  \begin{equation}\label{eq:pointwise-stokes}
    L \le R_*\,\cE(\cO, e_0),
    \qquad
    R_* := 256\,(48 b_0)^2\,T_s\bigl[4(8H+1)\bigr]^3.
  \end{equation}
  \item Combining~\eqref{eq:pointwise-stokes} with~\eqref{eq:select-energy}, the chart-chain probability \(\ge \gamma/4\) on \(F_\xi\), and Proposition~\ref{prop:mesh-limit}(1) yields, for all \(s \ge s_0 \ge 2048\), all \(0 < r \le R(s)\), all \(L \ge L_0(s)\), and all axes \(i\),
  \begin{equation}\label{eq:self-linear}
    \int_{G_\xi} S_i\,d\mu \ge a L,
    \qquad
    I_L \ge a L,
    \qquad
    a := \frac{\gamma}{8 R_*} > 0.
  \end{equation}
\end{enumerate}
\end{proposition}

\section{Exponential Suppression of Total Winding}\label{sec:cancel}

To match the \(r\)-uniform linear lower bound~\eqref{eq:self-linear} with an equally \(r\)-uniform exponential upper bound on \(I_L + J_L = \E[W_i^2]\), we must overcome the divergence of \(B = \beta U = s/(2r^2)\) as \(r \downarrow 0\). We first upgrade the canonical sector projection to be independent of both temperature and hopping ratio, then extract an \((r/r_*)^2\) prefactor under real displacement tilting, and finally derive a real-hop exponential moment that concentrates the winding moments onto the exact neutral opposite-winding event \(A_i\).

\subsection{Temperature-uniform projection and real-tilt decay}\label{subsec:uniform-proj}

Decompose each discrete-time spacetime routing configuration into compatible connected active spacetime components \(\gamma\) carrying integer excess particle charge \(Q(\gamma)\) (relative to unit occupancy) and incompatibility neighborhood \(\mathcal{N}(\gamma)\), forming an abstract polymer gas~\cite{Kotecky1986} (for a related spacetime loop expansion about unit filling with local occupation cap two, see~\cite[Sec.~3]{Fernandez2006}). Throughout this subsection, let \(\E_h\) denote the full-sector (grand-canonical) expectation normalized by \(Z_{\mathrm{all}}(h)\) at auxiliary chemical potential \(h\). As in~\cite{MisakiMottCycles}, we center \(\abs{h} \le 1/8\) so that \(\E_h[\sum_\gamma Q(\gamma)] = 0\); whereas~\cite{MisakiMottCycles} then projected onto the neutral sector by inserting only stationary vacancies (whose bare \(h = 0\) activity decays as \(\ee^{-B/2}\) and therefore deteriorates as \(B \to \infty\)), here we enlarge the insertion/deletion candidate family and control both low- and high-intensity regimes uniformly via the mean absolute charge intensity \(a_Q := \E_h[\sum_\gamma \abs{Q(\gamma)}]\), which obeys
\begin{equation}\label{eq:aQ-bounds}
  L^3 \ee^{-B(17/32 - \abs{h})} \le a_Q \le L^3.
\end{equation}
Assigning each component the charge-weighted penalty \(\abs{Q(\gamma)}(\abs{Q(\gamma)} + 16\abs{\mathcal{N}(\gamma)}/B)\) (which vanishes on neutral components) bounds the \(\E_h\)-expected large-component penalty summed over multiply charged components (\(\abs{Q(\gamma)} \ge 2\)) and charged long-support components (\(\abs{\supp(\gamma)} > B\)) by \(a_Q/4\).

\begin{proposition}[Temperature-uniform canonical sector comparison]\label{prop:uniform-proj}
There exists a universal numerical constant \(D_{\mathrm{proj}} > 0\) independent of \(L\), \(B\), \(r\), and the time-mesh refinement such that, for every \(L \ge 3\), \(K_{\mathrm{cap}} \ge 2\), \(m \in \Nat\), layer width \(\Delta\tau \in [512, 1024]\) (so \(B = (m+1)\Delta\tau \ge 512\) and \(r \le r_* := \ee^{-131}/1536 \le \ee^{-\Delta\tau/8 - 3}/1536\)), \(0 < r \le r_*\), and every microstep refinement \(n \in \Nat\), there exists \(\abs{h} \le 1/8\) for which the sector partition functions \(Z_{q_{\mathrm{sec}}}\) at excess charge \(q_{\mathrm{sec}} \in \Z\) satisfy
\begin{equation}\label{eq:uniform-sectors}
  Z_{q_{\mathrm{sec}}} \le D_{\mathrm{proj}}\, Z_0 \quad (\forall\, q_{\mathrm{sec}} \in \Z),
  \qquad
  Z_{\mathrm{all}} \le D_{\mathrm{proj}} \sqrt{L^3}\, Z_0.
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
Set a universal intensity cutoff \(\kappa_{\mathrm{cut}} := 1 + 4096\,S_0\), where \(S_0 > 0\) is a universal geometric spread constant bounding polymer incompatibility overlaps. If \(\sqrt{a_Q} \le \kappa_{\mathrm{cut}}\), directly erasing all charged components yields \(Z_{\mathrm{all}} \le \exp(146\,\kappa_{\mathrm{cut}}^2)\,Z_0\). If \(\sqrt{a_Q} > \kappa_{\mathrm{cut}}\), take \emph{all} components \(\gamma\) with \(Q(\gamma) = -1\) and \(\abs{\supp(\gamma)} \le B\) as insertion/deletion candidates; their mean count is at least \(a_Q/4\), while the mean component penalty bound \(\le 146 a_Q\) bounds both the total-charge variance and the candidate-count variance by \(146 a_Q\). Performing single-charge sector shifts (inserting or deleting one candidate component at a time) yields~\eqref{eq:uniform-sectors} with the same universal constant \(D_{\mathrm{proj}}\) in both regimes.
\end{proof}

Now tilt every nearest-neighbor hopping rate along axis \(i\) by \(\ee^{\lambda\,\mathrm{step}_i(e)}\) with real parameter \(\abs{\lambda} \le 3\). On any closed spacetime component \(\gamma\), let \(m(\gamma)\) denote its number of real spatial hops; the total tilted weight is unchanged unless \(\gamma\) wraps across the torus (\(\abs{\supp(\gamma)} \ge L\)) and satisfies \(m(\gamma) \ge 2\) (since a closed component cannot have a single spatial hop). Rescaling \(0 < r \le r_* := \ee^{-131}/1536\) extracts an explicit factor \((r/r_*)^{m(\gamma)} \le (r/r_*)^2\) on every changed component:
\begin{equation}\label{eq:tilt-r2}
  \sum_{\gamma \text{ changed}} w_{\mathrm{tilt},r}(\gamma)
  \le \biggl(\frac{r}{r_*}\biggr)^2 \sum_{\abs{\supp(\gamma)}\ge L} w_{\mathrm{tilt},r_*}(\gamma)
  \le \biggl(\frac{r}{r_*}\biggr)^2 (m+1) L^3 \ee^{-L}
  \le \frac{s}{r_*^2} L^3 \ee^{-L},
\end{equation}
where we used \(m + 1 = s/(2 r^2 \Delta\tau) \le s/(1024 r^2) \le s/r^2\). The factor \(r^2\) cancels the diverging layer count \(m + 1\) identically. Whenever \(L \ge 48 s / r_*^2\), the right-hand side of~\eqref{eq:tilt-r2} is at most \(1/2\), so Proposition~\ref{prop:uniform-proj} yields the discrete-mesh tilt ratio bound \(Z_{\mathrm{tilt}}(\lambda)/Z_0 \le 2 D_{\mathrm{proj}}\) for \(\abs{\lambda} \le 3\); passing to the continuous-time limit \(n \to \infty\) at \(K_{\mathrm{cap}} = L^3\) and applying the real-tilt inequality \(\ee^L \E[W_i^2] \le Z_{\mathrm{tilt}}(+3)/Z_0 + Z_{\mathrm{tilt}}(-3)/Z_0\) establishes the universal bound:

\begin{theorem}[Universal \(r\)-uniform exponential upper bound on total winding]\label{thm:total-upper}
Set \(C := 4 D_{\mathrm{proj}} > 0\) and \(r_* := \ee^{-131}/1536\). For every \(s \ge 2048\), every \(0 < r \le r_*\), every integer \(L \ge \max(3, 48 s/r_*^2)\), and every axis \(i \in \{1,2,3\}\),
\begin{equation}\label{eq:total-exp}
  0 \le I_L + J_L = \E\bigl[W_i^2\bigr] = \beta L\,\Upsilon_{i,L} \le C \ee^{-L}.
\end{equation}
\end{theorem}

Combining Theorem~\ref{thm:total-upper} with Proposition~\ref{prop:stokes-self} and the coexistence bounds of~\cite{MisakiMottCycles} yields the uniform winding-cancellation estimates across the full strong-coupling regime: for all \(L \ge L_0(s)\) and all \(0 < r \le R(s)\), \(I_L \ge a L\), \(0 < I_L + J_L \le C\ee^{-L}\) (strict positivity from Theorem~\ref{thm:timed-law}(2)), \(J_L/L \le -a/2\), and \(0 < 1 + J_L/I_L \le C\ee^{-L}/(a L)\).

\subsection{Real-hop exponential moments and neutral opposition}\label{subsec:neutral}

Because \(W_1, W_2, W_3 \in \Z\), Theorem~\ref{thm:total-upper} gives immediately by Markov's inequality that the non-neutral event \(N_0^c = \{\exists\,j : W_j \ne 0\}\) satisfies
\begin{equation}\label{eq:nonneutral}
  \mu(N_0^c) \le \sum_{j=1}^3 \E\bigl[W_j^2\bigr] \le 3 C \ee^{-L}.
\end{equation}
To control the contribution of \(N_0^c\) to \(I_L = \E[S_i]\) without incurring an \(r^{-1}\) penalty from diagonal waiting steps, we bound an exponential moment of the \emph{real-hop count} \(H_{\mathrm{hop}}\) alone:

\begin{lemma}[Real-hop exponential moment and event tail bound]\label{lem:hop-tail}
Let \(L \ge 3\), \(s > 0\), and \(0 < r \le 1/512\), with \(B = s/(2 r^2)\).
\begin{enumerate}
  \item Scaling every real hop weight by \(q = 2\ee\) yields \(\E[(2\ee)^{H_{\mathrm{hop}}}] = Z_L(2\ee r, B)/Z_L(r, B)\). Since \(Z_L(r,B) \ge 1\) (the stationary single-occupancy configuration has potential \(0\)) and applying the vacancy-weighted similarity transform \((512 r)^{\#\{\text{empty sites}\}}\) bounds the tilted generator row sums, we obtain
  \begin{equation}\label{eq:hop-moment}
    \E\bigl[(2\ee)^{H_{\mathrm{hop}}}\bigr] \le \exp\bigl((2 + 10000 s) L^3\bigr).
  \end{equation}
  \item Since \(S_i = \sum_{\cC} W_{\cC,i}^2 \le (H_{\mathrm{hop}}/L)^2\), setting \(M_s := [2(3 + 10000 s)]^2\) yields, for every measurable event \(E\),
  \begin{equation}\label{eq:event-bound}
    \int_E S_i\,d\mu \le M_s L^4\,\mu(E) + 4 \ee^{-L}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof outline]
Writing \(\alpha_s := 3 + 10000 s\), split according to whether \(H_{\mathrm{hop}} \le 2\alpha_s L^3\) or \(H_{\mathrm{hop}} > 2\alpha_s L^3\). In the first case \((H_{\mathrm{hop}}/L)^2 \le M_s L^4\). In the second case, \(n^2 \le 4\ee^n\) and \(\ee^{\alpha_s L^3} \le 2^n\) (as \(\ee^{1/2} \le 2\)) imply \((n/L)^2 \le n^2 \le 4\ee^{-\alpha_s L^3}(2\ee)^n\). Integrating against \(\mu\) and applying~\eqref{eq:hop-moment} gives an extra remainder at most \(4\ee^{-L^3} \le 4\ee^{-L}\).
\end{proof}

On the neutral event \(N_0 = \{W_1 = W_2 = W_3 = 0\}\), either \(S_i = 0\) or there exist two distinct cycles \(\cC \ne \cD\) with \(W_{\cC,i} > 0\) and \(W_{\cD,i} < 0\). Denote the latter exact neutral opposite-winding event by \(A_i\), and set \(Q_i := \int_{A_i} S_i\,d\mu\) and \(\widetilde{Q}_i := \int_{A_i} D^{\mathrm{off}}_i\,d\mu\). Because \(S_i = 0\) on \(N_0 \setminus A_i\), we have \(I_L - Q_i = \int_{N_0^c} S_i\,d\mu\). Applying~\eqref{eq:nonneutral} and~\eqref{eq:event-bound} with \(K := 3 C M_s + 4\) gives
\begin{equation}\label{eq:exact-opposed}
  0 \le I_L - Q_i \le K L^4 \ee^{-L},
  \qquad
  \widetilde{Q}_i = -Q_i,
  \qquad
  \abs{J_L - \widetilde{Q}_i} \le (K + C) L^4 \ee^{-L},
\end{equation}
and once \(L \ge L_0(s)\), \(Q_i \ge a L/2\) and (reapplying~\eqref{eq:event-bound} to \(E = A_i\)) \(\mu(A_i) \ge a/(4 M_s L^3)\). Restricting identically to the macroscopic-cycle event \(G_d = \{\max_{\cC}\abs{\cC} > d L^3\}\) with \(d := \min(d_{\mathrm{pair}}, \Gamma/4) \le \xi\) uses \(I_{G_d} \ge I_{G_\xi} \ge a L\), nonnegativity \(0 \le I_{G_d} + J_{G_d} = \int_{G_d} W_i^2\,d\mu \le I_L + J_L \le C\ee^{-L}\), and monotonicity \(I_{G_d} - Q_{G,i} = \int_{G_d \setminus A_i} S_i\,d\mu \le I_L - Q_i \le K L^4\ee^{-L}\), establishing exponential cancellation on \(G_d\) together with exact neutral opposition on \(G_d \cap A_i\) (with \(\mu(G_d \cap A_i) \ge b/L^3\), \(Q_{G,i} \ge a L/2\), and \(D_{G,i} = -Q_{G,i}\)).

\section{Volume-Independent Macroscopic Winding}\label{sec:macro}

Sections~\ref{sec:switch}--\ref{sec:cancel} proved \(I_{G_d} = \int_{G_d} S_i\,d\mu \ge a L\) together with exact neutral opposition on \(G_d \cap A_i\), but left two sharper questions open:
\begin{enumerate}
  \item \emph{Filtering out short cycles.} On a history in \(G_d\), \(S_i = \sum_{\cC} W_{\cC,i}^2\) sums over \emph{all} cycles; could the linear winding come from short cycles while the macroscopic cycles remain unwound?
  \item \emph{Ruling out rare-event concentration.} Even after proving \(\E[S_{\delta,i}] \ge a L\) strictly for macroscopic cycles \(\abs{\cC} \ge \delta L^3\), an expectation lower bound alone only yields an inverse-volume probability \(\mu(E_i) \ge p/L^3\) (via Lemma~\ref{lem:hop-tail}), leaving open rare-event concentration (such as winding of order \(L^2\) on an event of probability \(O(L^{-3})\), or winding of order \(L\) with probability \(O(L^{-1})\)).
\end{enumerate}
We resolve both issues in two stages: first via a size-filtered finite-circuit probe and hierarchical defect-path cost accounting, and then via a fourth-moment split-resistance inequality, a dyadic bounded response, a full three-dimensional chart-window relay, and trigonometric continuous-time transfer.

\subsection{Size-filtered circuit probe and macroscopic self-winding}\label{subsec:macro-moment}

Assign mass \(\rho(x) = 1/V\) to each time-zero particle label on the section \(E\), so that every wire subset \(T \subseteq \alpha\) has normalized section mass \(\rho(T) := \abs{T \cap E}/V\). On the conditioned fair-switch circuit \(D\), let \(S^{\mathrm{mac}}_\delta(\pi_c) := \sum_{\cC : \rho(\cC) > \delta} W_{\cC}^2\) restrict the squared winding sum strictly to cycles of section mass exceeding \(\delta\), and let \(\mathcal{G}(A) \subseteq \iota\) denote the set of internal switches with both inputs in \(A\). Rather than using the bare harmonic voltage from Section~\ref{sec:switch}, we introduce a support-dependent trial field \(R(T, j)\) indexed by wire subsets \(T \subseteq \alpha\) and switches \(j \in \iota\) that vanishes whenever \(\rho(T) \le 3\delta\) (the \(3\delta\) cutoff ensures that short-cycle scores vanish even after merging two daughters). For any real multiplier \(z \in \R\), completing the square pointwise on every cycle of mass \(> \delta\) and vanishing identically on short cycles yields the variational inequality
\begin{equation}\label{eq:probe-moment}
  2 z\,\E_{\mathrm{coins}}\bigl[\mathcal{P}(D, R)\bigr]
  - z^2\,\mathcal{Q}(\delta, K_{\mathrm{add}}, B_R)
  \le \E_{\mathrm{coins}}\bigl[S^{\mathrm{mac}}_\delta(\pi_c)\bigr],
\end{equation}
where \(\mathcal{P}(D, R)\) is the linear pairing of \(R\) with the cycle seam displacements, \(b_j \ge R(T,j)^2\) bounds the squared per-switch field, \(B_R := \sum_j b_j\), \(K_{\mathrm{add}} \ge 0\) bounds the aggregate quadratic merge shift
\[
  \sum_{B \in \mathrm{cyc}(f)\setminus\{A\}} \sum_{j \in \mathcal{G}(A)} \bigl(R(A,j) - R(A\cup B,j)\bigr)^2 \le K_{\mathrm{add}}
\]
for every permutation \(f \in S_\alpha\) and every cycle \(A \in \mathrm{cyc}(f)\), and the quadratic variance bound is \(\mathcal{Q}(\delta, K_{\mathrm{add}}, B_R) = 3 B_R + 16(3 + 2/\delta)(K_{\mathrm{add}} + B_R)\).

To build local dual-path test fields keeping \(B_R\) and \(K_{\mathrm{add}}\) of order \(O_s(L^3)\) across all \(J_* + 1\) charts, assume the centered multiscale layout (\(o = (2,2,2)\)) and all-chart hierarchical defect control on both physical and switch fields (which guarantees unit site weight \(w(x) = 1\) at safe sites). Letting \(W(v) := \sum_{k=0}^{n-1} w(v_k)\) denote the path weight, every reduced strip path \(v = (v_0, \dots, v_n)\) of length \(n\) (staying in the strip with step size at most \(4H\)) satisfying \(8 W(v) < n\) is charged to a hierarchical defect center across scales \(\ell_k = b_0^{\max(0, 4k - 3)}\) and density thresholds \(\theta_k = 1/4 - 1/(16\cdot 2^k)\), yielding
\begin{equation}\label{eq:all-fees}
  \frac{n}{8} \le W(v) + \min\bigl(\Lambda_{\max},\, \Phi_{\mathrm{def}}(v_0)\bigr),
  \qquad
  \sum_{x\in\Lambda_L} \Phi_{\mathrm{def}}(x) \le (J_* + 1)\cdot 8\cdot 23^3\, L^3,
\end{equation}
where \(\Lambda_{\max}\) is the strip-width cap and \(\Phi_{\mathrm{def}}(x)\) is the cumulative defect charge at site \(x\). On each conditioned circuit, letting \(\mathcal{G}_{\mathrm{str}}\) be the event that the marked cycle carries section mass at least \(6\delta\) and achieves unit strip flux efficiency (\(\eta_{\mathrm{str}} = 1\)), the strip-pairing lower bound yields a positive pairing term \(2 z(6\delta\,\mathcal{A}_{\mathrm{str}})\,\Prob_{\mathrm{coins}}(\mathcal{G}_{\mathrm{str}})\) against the quadratic cost \(C_s z^2 L^3\), where \(\mathcal{A}_{\mathrm{str}} \ge c_{\mathrm{area}}(b_0)\,L^2\) is the effective strip cross-sectional area. Averaging over the discrete-time spacetime routing configurations together with a uniform positive lower bound on the probability of \(\mathcal{G}_{\mathrm{str}}\) yields a signal of order \(c_s z L^2\), and choosing \(z \asymp_s L^{-1}\) produces a linear \(\Omega_s(L)\) lower bound on the discrete mesh. Passing to continuous time via Proposition~\ref{prop:mesh-limit}(2) with \(T(x)\) and \(\ind{\abs{\cC} \ge \delta L^3}\) establishes the uniform macroscopic-only moment bound: setting \(\delta := \xi/3\), there exist \(R(s), a(s) > 0\) and \(L_0(s) \ge 3\) such that \(\E[S_{\delta,i}] \ge a L\) uniformly for all \(L \ge L_0(s)\), \(0 < r \le R(s)\), and all axes \(i\).

A direct consequence is the intermediate inverse-volume same-cycle neutral bound: because at most \(1/\delta\) disjoint cycles can have size at least \(\delta L^3\), setting \(b := \sqrt{a\delta/4}\) caps \(S_{\delta,i}\) off the event \(M_{\delta,b,i} = \{\exists\,\cC : \abs{\cC} \ge \delta L^3,\;\abs{W_{\cC,i}} \ge b\sqrt{L}\}\) by \((b^2/\delta) L = a L/4\), while the non-neutral complement contributes at most \(O_s(L^4 \ee^{-L})\) by~\eqref{eq:exact-opposed}. Hence \(\int_{E_i} S_{\delta,i}\,d\mu \ge (a/2) L\), \(\int_{E_i} D^{\mathrm{off}}_{\delta,i}\,d\mu = -\int_{E_i} S_{\delta,i}\,d\mu\), and \(\mu(E_i) \ge p/L^3\).

\subsection{Fourth-moment split resistance and dyadic response}\label{subsec:fourth-dyadic}

To upgrade \(\mu(E_i) \ge p/L^3\) to a \emph{volume-independent} positive probability \(\mu(E_i) \ge p > 0\), we control the fourth moment of daughter windings and replace the unbounded quadratic observable \(W_{\cC,i}^2\) by a uniformly bounded dyadic response.

On a realizable single-cycle parent wire set \(T \subseteq \alpha\) with marked root \(e_0 \in T\), let \(h_j := (j(x_j) - j(y_j))/2\) be the half-difference of the \emph{entering} current \(j = v_{\mathrm{cond}} + \tilde{q}\) across the two inputs \((x_j, y_j)\) of internal switch \(j \in \mathcal{G}(T)\), so that the half-norm \(H_T := \sum_{j \in \mathcal{G}(T)} h_j^2 = \cE(T, e_0)/2\) equals half of the parent Dirichlet energy~\eqref{eq:switch-energy}. Define the normalized two-cycle splitting expectation
\[
  [f]_2 := \frac{1}{p_1(T)}\,\E_{\mathrm{coins}}\bigl[\ind{\text{\(T\) splits into two cycles } \cC \sqcup \cC'}\, f(\cC')\bigr],
\]
and let \(Y := W_{\cC'}\) be the daughter winding on the component \(\cC'\) not containing \(e_0\). Switch-flipping isometry yields \([Y^2]_2 = H_T\). Defining the split resistance \(R_T(x,y) := [\ind{\text{\(x,y\) separated by the two-cycle split}}]_2\), the split-resistance-weighted energy is
\begin{equation}\label{eq:exposure-def}
  E_T := \sum_{j \in \mathcal{G}(T)} h_j^2\,\bigl(R_T(e_0, x_j) + R_T(e_0, y_j)\bigr).
\end{equation}
Controlling mixed cross-terms across distinct switch pairs proves the fourth-moment inequality for every realizable support \(T\) (by restricting to the circuit where all switches are internal to \(T\)):
\begin{equation}\label{eq:fourth-moment}
  \bigl[Y^4\bigr]_2 \le 6 H_T E_T.
\end{equation}
Whenever \(E_T \le K_{\mathrm{res}} H_T\) and \(H_T > 0\), truncating at \(R := 12 K_{\mathrm{res}} H_T\) bounds the discarded second-moment weight via \(R Y^2\ind{Y^2 > R} \le Y^4\) and~\eqref{eq:fourth-moment} by \(H_T/2\), retaining at least half of \([Y^2]_2 = H_T\) on \(Y^2 \le R\).

Next, define across dyadic scales \(d_k := 2^k L\) (\(k = 0, \dots, n_{\mathrm{sc}} - 1\)) the scalar response function and its Hilbert-space resolvent field:
\begin{equation}\label{eq:dyadic-kernel}
  a_d(H) := \frac{\sqrt{d}}{d + H},
  \qquad
  \beta_d(H) := \frac{d}{d + H},
  \qquad
  F_d(w) := a_d(w^2)\,w = \frac{\sqrt{d}\,w}{d + w^2}.
\end{equation}
Telescoping \(a_d(H)^2 \le 4((d+H)^{-1} - (2d+H)^{-1})\) and \(a_d(H)^2 H \le 2(\beta_{2d}(H) - \beta_d(H))\) yields the exact scale-uniform ceiling and small-winding bound:
\begin{equation}\label{eq:dyadic-bounds}
  \sum_{k=0}^{n_{\mathrm{sc}}-1} F_{2^k L}(w)^2 \le \min\!\biggl(2,\; \frac{4 w^2}{L}\biggr)
  \qquad (\forall\, w \in \R,\; n_{\mathrm{sc}} \ge 1),
\end{equation}
while for vector-valued switch fields \(F_d(x) := a_d(\norm{x}^2)\,x\), the exact difference identity
\begin{equation}\label{eq:field-balance}
  \norm{F_d(x) - F_d(y)}^2 + \bigl(\beta_d(\norm{x}^2) - \beta_d(\norm{y}^2)\bigr)^2
  = a_d(\norm{x}^2)\,a_d(\norm{y}^2)\,\norm{x - y}^2
\end{equation}
controls merge variations of the dyadic trial fields without losing uniformity in the number of scales.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.96cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (7.65,5.25);

  \draw[subgray!70,dotted,line width=0.8pt] (1.15,4.772) -- (7.65,4.772);
  \draw[subgray!70,dotted,line width=0.8pt,domain=0:0.7071,samples=40,smooth]
    plot ({1.15 + 1.625*\x}, {0.95 + 1.9111*(4*\x*\x)});

  \draw[phaseblue,line width=1.05pt,domain=0:4,samples=90,smooth]
    plot ({1.15 + 1.625*\x}, {0.95 + 1.9111*(\x*\x / ((1+\x*\x)*(1+\x*\x)))});
  \draw[accentamber,densely dashed,line width=1.05pt,domain=0:4,samples=90,smooth]
    plot ({1.15 + 1.625*\x}, {0.95 + 1.9111*(2*\x*\x / ((2+\x*\x)*(2+\x*\x)))});
  \draw[counterred,dash dot,line width=1.05pt,domain=0:4,samples=90,smooth]
    plot ({1.15 + 1.625*\x}, {0.95 + 1.9111*(4*\x*\x / ((4+\x*\x)*(4+\x*\x)))});

  \draw[black,line width=1.3pt,domain=0:4,samples=90,smooth]
    plot ({1.15 + 1.625*\x},
      {0.95 + 1.9111*(
        (\x*\x/((1+\x*\x)*(1+\x*\x))) +
        (2*\x*\x/((2+\x*\x)*(2+\x*\x))) +
        (4*\x*\x/((4+\x*\x)*(4+\x*\x))) +
        (8*\x*\x/((8+\x*\x)*(8+\x*\x))) +
        (16*\x*\x/((16+\x*\x)*(16+\x*\x)))
      )});

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.30,5.12) {(a)};

  \node[anchor=south west,font=\fontsize{6.4pt}{7.2pt}\selectfont,text=subgray,inner sep=0pt]
    at (2.40,4.82) {Uniform bound \(\min(2,\,4 w^2/L)\)};

  \draw[black,line width=1.3pt] (4.55,4.36) -- (5.02,4.36);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,inner sep=0pt]
    at (5.12,4.36) {\(\sum_{k=0}^{4} F_{2^k L}^2\)};

  \draw[phaseblue,line width=1.05pt] (4.55,3.88) -- (5.02,3.88);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,inner sep=0pt]
    at (5.12,3.88) {\(F_L(w)^2\)};

  \draw[accentamber,densely dashed,line width=1.05pt] (4.55,3.52) -- (5.02,3.52);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,inner sep=0pt]
    at (5.12,3.52) {\(F_{2L}(w)^2\)};

  \draw[counterred,dash dot,line width=1.05pt] (4.55,3.16) -- (5.02,3.16);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,inner sep=0pt]
    at (5.12,3.16) {\(F_{4L}(w)^2\)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (7.65,5.25);
\foreach \u/\lab in {0/0, 1/1, 2/2, 3/3, 4/4} {
  \pgfmathsetmacro{\tx}{1.15 + 1.625*\u}
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.25) -- (\tx,5.13);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lab\)};
}
\foreach \u in {0.5, 1.5, 2.5, 3.5} {
  \pgfmathsetmacro{\tx}{1.15 + 1.625*\u}
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.25) -- (\tx,5.18);
}
\foreach \yv/\lab in {0/0, 0.5/0.5, 1.0/1.0, 1.5/1.5, 2.0/2.0} {
  \pgfmathsetmacro{\ty}{0.95 + 1.9111*\yv}
  \draw[black,line width=0.55pt] (1.15,\ty) -- (1.27,\ty);
  \draw[black,line width=0.55pt] (7.65,\ty) -- (7.53,\ty);
  \node[left=2pt,font=\scriptsize] at (1.15,\ty) {\(\lab\)};
}
\foreach \yv in {0.25, 0.75, 1.25, 1.75} {
  \pgfmathsetmacro{\ty}{0.95 + 1.9111*\yv}
  \draw[black,line width=0.4pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.4pt] (7.65,\ty) -- (7.58,\ty);
}
\node[font=\footnotesize] at (4.40,0.28) {Dimensionless winding \(\abs{w}/\sqrt{L}\)};
\node[rotate=90,font=\footnotesize] at (0.34,3.10) {Squared dyadic response};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.25,5.24) {(b)};

\node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray,inner sep=0pt]
  at (8.85,5.12) {Periodic chart chain (\(J_* {+} 1\) charts): \(L \le R_*\,\cE(\cO,e_0)\)};

\draw[black,line width=0.75pt] (9.75,3.22) -- (15.45,3.22);
\draw[black,line width=0.75pt] (9.75,4.62) -- (15.45,4.62);
\draw[subgray!60,densely dashed,line width=0.65pt] (9.75,3.22) -- (9.75,4.62);
\draw[subgray!60,densely dashed,line width=0.65pt] (15.45,3.22) -- (15.45,4.62);
\foreach \cx in {10.89,12.03,13.17,14.31} {
  \draw[subgray!25,line width=0.45pt] (\cx,3.22) -- (\cx,4.62);
}
\fill[counterredfill] (12.16,3.70) rectangle (13.04,4.16);
\draw[counterred,densely dashed,line width=0.7pt] (12.16,3.70) rectangle (13.04,4.16);
\node[anchor=east,font=\fontsize{5.8pt}{6.6pt}\selectfont,text=counterred,align=right,inner sep=0pt]
  at (12.06,3.93) {defect\\[-0.5pt]region};

\draw[phaseblue,line width=1.25pt] (12.60,3.22) -- (12.60,3.70);
\draw[phaseblue,densely dotted,line width=1.15pt] (12.60,3.70) -- (12.60,4.16);
\draw[phaseblue,line width=1.25pt,->] (12.60,4.16) -- (12.60,4.62);
\fill[phaseblue] (12.60,3.22) circle (1.7pt);
\fill[phaseblue] (12.60,4.62) circle (1.7pt);

\node[anchor=east,font=\fontsize{6.2pt}{7.0pt}\selectfont] at (9.66,3.22) {\(\psi_{\mathrm{dual}}{=}0\)};
\node[anchor=east,font=\fontsize{6.2pt}{7.0pt}\selectfont] at (9.66,4.62) {\(\lfloor W_{\mathrm{strip}}/4\rfloor\)};
\node[anchor=west,font=\fontsize{6.0pt}{7.0pt}\selectfont,text=phaseblue,align=left,inner sep=0pt]
  at (13.18,3.93) {min-weight\\[-0.5pt]\(\psi_{\mathrm{dual}}\) path};

\draw[phaseblue,line width=1.15pt]
  (9.25,1.92) .. controls (9.25,2.48) and (10.30,2.48) .. (10.50,2.10);
\draw[phaseblue,line width=1.15pt]
  (9.25,1.92) .. controls (9.25,1.36) and (10.30,1.36) .. (10.50,1.74);
\draw[phaseblue,line width=1.15pt]
  (10.90,2.10) .. controls (11.10,2.48) and (11.95,2.48) .. (11.95,1.92);
\draw[phaseblue,line width=1.15pt]
  (10.90,1.74) .. controls (11.10,1.36) and (11.95,1.36) .. (11.95,1.92);
\fill[phasebluefill,fill opacity=0.65] (10.44,1.62) rectangle (10.96,2.22);
\draw[phaseblue,line width=0.6pt] (10.44,1.62) rectangle (10.96,2.22);
\draw[phaseblue,line width=1.0pt] (10.50,2.10) -- (10.90,1.74);
\draw[phaseblue,line width=1.0pt] (10.50,1.74) -- (10.90,2.10);
\fill[black] (9.25,1.92) circle (2.0pt);
\node[left=2pt,font=\fontsize{6.3pt}{7.0pt}\selectfont] at (9.25,1.92) {\(e_0\)};
\node[above=2pt,font=\fontsize{6.1pt}{6.8pt}\selectfont,text=phaseblue] at (10.70,2.22) {switch \(j\)};

\draw[black,->,line width=0.8pt] (12.14,1.92) -- (12.74,1.92);
\node[above=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont] at (12.44,1.92) {flip \(j\)};

\draw[phaseblue,line width=1.15pt]
  (12.96,1.92) .. controls (12.96,2.48) and (13.94,2.48) .. (14.14,2.10);
\draw[phaseblue,line width=1.15pt]
  (12.96,1.92) .. controls (12.96,1.36) and (13.94,1.36) .. (14.14,1.74);
\draw[counterred,densely dashed,line width=1.15pt]
  (14.54,2.10) .. controls (14.74,2.48) and (15.58,2.48) .. (15.58,1.92);
\draw[counterred,densely dashed,line width=1.15pt]
  (14.54,1.74) .. controls (14.74,1.36) and (15.58,1.36) .. (15.58,1.92);
\fill[phasebluefill,fill opacity=0.45] (14.08,1.62) rectangle (14.60,2.22);
\draw[subgray!65,line width=0.55pt] (14.08,1.62) rectangle (14.60,2.22);
\draw[phaseblue,line width=1.0pt]
  (14.14,2.10) .. controls (14.27,1.98) and (14.27,1.86) .. (14.14,1.74);
\draw[counterred,densely dashed,line width=1.0pt]
  (14.54,2.10) .. controls (14.41,1.98) and (14.41,1.86) .. (14.54,1.74);
\fill[black] (12.96,1.92) circle (1.9pt);
\node[font=\fontsize{6.3pt}{7.0pt}\selectfont,text=phaseblue] at (13.56,1.92) {\(\cC\)};
\node[font=\fontsize{6.3pt}{7.0pt}\selectfont,text=counterred] at (15.10,1.92) {\(\cC'\)};

\node[font=\fontsize{6.1pt}{7.0pt}\selectfont,text=subgray]
  at (10.60,1.12) {Parent \(T\) (\(H_T = \cE/2\))};
\node[font=\fontsize{6.1pt}{7.0pt}\selectfont,text=subgray]
  at (14.28,1.12) {\([Y^2]_2{=}H_T,\; [Y^4]_2\le 6 H_T E_T\)};
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray]
  at (12.40,0.44) {Bounded response \(F_{2^k L}\) + wave transfer \(\Rightarrow \mu(M_{\delta,b,i}) \ge p\)};
\end{tikzpicture}
\caption{Key analytical ingredients for the volume-independent same-cycle winding bound (Section~\ref{sec:macro}).
\textbf{(a)} Exact plots of the squared dyadic responses \(F_{2^k L}(w)^2 = 2^k L w^2/(2^k L + w^2)^2\) for \(k = 0,1,2\) alongside the five-scale cumulative sum \(\sum_{k=0}^{4} F_{2^k L}(w)^2\) versus \(\abs{w}/\sqrt{L}\); for every number of scales, the sum is at most \(\min(2, 4w^2/L)\) (dotted,~\eqref{eq:dyadic-bounds}), preventing rare large-winding excursions from dominating the lower bound.
\textbf{(b)} Top: defective-grid discrete Stokes duality across the periodic chain of \(J_* + 1\) charts (\(J_* = 48 b_0\) relay steps); within the strip, every zero-weight site (\(w_{\mathrm{site}} = 0\)) lies inside a defect neighborhood (the dotted segment illustrates a run of zero-weight sites), and repeated visits are excised in the crossing estimate to force \(\psi_{\mathrm{dual}} = \lfloor W_{\mathrm{strip}}/4\rfloor\) on the top boundary and \(L \le R_*\,\cE(\cO,e_0)\). Bottom: flipping an internal fair switch \(j\) from crossing to parallel toggles a realizable single-cycle parent \(T\) into \(\cC \sqcup \cC'\), linking the daughter winding \(Y = W_{\cC'}\) to the half-energy \(H_T = \cE(T,e_0)/2\) and split-resistance-weighted energy \(E_T\).}
\label{fig:proof}
\end{figure}

Weighting parent wire sets \(T\) by a local test weight \(\chi(T) \in [0,1]\) (supported on realizable parent cycles through \(e_0\) of macroscopic mass \(\rho(T) > 3\delta\)) obtained by restricting a monotone cutoff weight whose support enforces the split-resistance bound \(E_T \le M_{\mathrm{res}} H_T\) evaluated on the corresponding restricted active switch circuit (via hierarchical shell resistance bounds and single-window dipole comparisons), integration by parts over the fair coins gives an exact circuit response identity. Let \(\mathcal{G}_{\mathrm{3D}}\) be the full-window regular event on which the torus-wrapping chart chain \(\mathcal{B}_i\) holds and both the physical defect sets and the induced switch-field defect sets are hierarchically controlled across all translated three-dimensional charts. On each conditioned switch circuit, the fair-coin comparison yields a response inequality driven by \(6\delta\,\Prob_{\mathrm{coins}}(\mathcal{G}_{\mathrm{3D}})\), where the probability construction sets its own mass threshold \(\delta := 1/(24(48 b_0 H)^3)\). Averaging over the discrete-time spacetime routing configurations, lower-bounding the \(\mathcal{G}_{\mathrm{3D}}\) contribution by \(6\delta\gamma/2\), and choosing the fourth-moment cutoff large and the winding threshold factor \(v_1 > 0\) small (making the positive signal linear in \(v_1\) against an \(O(v_1^2)\) bounded-response error) yields a volume-independent discrete-mesh probability lower bound \(p_* > 0\).

\subsection{Chart-window relay and trigonometric transfer}\label{subsec:wave-transfer}

To reach all \((J_* + 1)^3\) translated three-dimensional windows from the initial box in at most \(3 J_* = 144 b_0\) steps without degrading the error budget, we fix the precision hierarchy \(\alpha(b_0) := 16^{3 J_* + 1}\) (spending successive sixteenth roots of the master precision), yielding a uniform discrete-mesh probability lower bound
\begin{equation}\label{eq:mesh-prob}
  \Prob_{\mathrm{mesh}}\bigl(\exists\,\cC : \abs{\cC} \ge \delta L^3,\; \abs{W_{\cC,i}} \ge v_1\sqrt{L}\bigr) \ge p_* > 0
\end{equation}
for all sufficiently fine microstep meshes \(n\).

Because the indicator of \(\{\abs{W_{\cC,i}} \ge v_1\sqrt{L}\}\) is discontinuous and not directly linear in an additive matrix representation, we transfer~\eqref{eq:mesh-prob} to continuous time at each fixed \((L, U, t, \beta)\) via finite trigonometric averages built from the wave recorder \(R_\omega(x)\) in~\eqref{eq:recorders}. For any integer \(n_{\mathrm{freq}} \ge 1\) and threshold \(d_{\mathrm{cut}} > 0\), set \(\omega_k := (2k+1)\pi/(2 n_{\mathrm{freq}} d_{\mathrm{cut}})\) (\(k = 0,\dots,n_{\mathrm{freq}}-1\)) and define the averaged wave response
\begin{equation}\label{eq:blend}
  \Phi_{n_{\mathrm{freq}}, d_{\mathrm{cut}}}(x)
  := \frac{1}{n_{\mathrm{freq}}} \sum_{k=0}^{n_{\mathrm{freq}}-1} \bigl(1 - \cos(\omega_k x)\bigr).
\end{equation}

\begin{lemma}[Trigonometric detection and continuous-time probability transfer]\label{lem:wave-transfer}
For every \(n_{\mathrm{freq}} \ge 1\), \(d_{\mathrm{cut}} > 0\), and \(x \in \R\), the averaged wave response satisfies \(0 \le \Phi_{n_{\mathrm{freq}}, d_{\mathrm{cut}}}(x) \le \min(2,\, (\pi/d_{\mathrm{cut}})\abs{x})\) and
\begin{equation}\label{eq:wave-detect}
  \frac{1}{2}\,\ind{\abs{x} \ge d_{\mathrm{cut}}}
  \le \Phi_{n_{\mathrm{freq}}, d_{\mathrm{cut}}}(x)
    + \frac{x^2}{(n_{\mathrm{freq}} d_{\mathrm{cut}})^2}.
\end{equation}
Consequently, fix \(L \ge 3\), \(U > 0\), \(t \ge 0\), \(\beta > 0\), \(i \in \{1,2,3\}\), fixed mesh parameters \(K_{\mathrm{cap}} \ge L^3\), \(m \in \Nat\), \(h \in \R\), and \(\Delta\tau > 0\) with \((m+1)\Delta\tau = \beta U\), and positive constants \(\delta, v_1, p_* > 0\). Whenever~\eqref{eq:mesh-prob} holds frequently as \(n \to \infty\), setting \(b := v_1 \delta p_* / (4\pi)\) and \(p := \delta p_*/8\) yields
\begin{equation}\label{eq:wave-conclusion}
  \mu\bigl(M_{\delta, b, i}\bigr) = \mu\bigl(\bigl\{\exists\,\cC : \abs{\cC} \ge \delta L^3,\; \abs{W_{\cC,i}} \ge b\sqrt{L}\bigr\}\bigr) \ge p.
\end{equation}
\end{lemma}

\begin{proof}
When \(d_{\mathrm{cut}} \le \abs{x} \le n_{\mathrm{freq}} d_{\mathrm{cut}}\), setting \(y = \pi x/(2 n_{\mathrm{freq}} d_{\mathrm{cut}})\) gives \(\abs{y} \le \pi/2\), \(\abs{\sin y} \ge 2\abs{y}/\pi = \abs{x}/(n_{\mathrm{freq}} d_{\mathrm{cut}}) \ge 1/n_{\mathrm{freq}}\), and the Dirichlet-kernel identity \(2\sin y \sum_{k=0}^{n_{\mathrm{freq}}-1}\cos((2k+1)y) = \sin(2 n_{\mathrm{freq}} y)\) implies \(\abs{\sum_k \cos((2k+1)y)} \le n_{\mathrm{freq}}/2\), hence \(\Phi_{n_{\mathrm{freq}}, d_{\mathrm{cut}}}(x) \ge 1/2\). When \(\abs{x} > n_{\mathrm{freq}} d_{\mathrm{cut}}\), the quadratic tail \((n_{\mathrm{freq}} d_{\mathrm{cut}})^{-2} x^2\) already exceeds \(1\), establishing~\eqref{eq:wave-detect}. Summing~\eqref{eq:wave-detect} over all cycles with \(\abs{\cC} \ge \delta L^3\) at \(d_{\mathrm{cut}} = v_1\sqrt{L}\), taking discrete-mesh expectations, and passing to \(n \to \infty\) via Proposition~\ref{prop:mesh-limit}(1)--(2) gives
\[
  \frac{p_*}{2}
  \le \E_{\mu}\!\biggl[\sum_{\abs{\cC}\ge \delta L^3} \Phi_{n_{\mathrm{freq}}, v_1\sqrt{L}}(W_{\cC,i})\biggr]
    + \frac{I_L}{(n_{\mathrm{freq}} v_1\sqrt{L})^2}.
\]
Because at most \(1/\delta\) cycles have size at least \(\delta L^3\), multiplying by \(\delta\) and bounding \(\Phi_{n_{\mathrm{freq}}, v_1\sqrt{L}}(W_{\cC,i})\) by \((\pi/(v_1\sqrt{L})) b\sqrt{L}\) on \(M_{\delta,b,i}^c\) and by \(2\) on \(M_{\delta,b,i}\) gives
\[
  \frac{\delta p_*}{2}
  \le \frac{\pi b}{v_1} + 2\,\mu(M_{\delta,b,i}) + \frac{\delta I_L}{(n_{\mathrm{freq}} v_1\sqrt{L})^2}.
\]
Letting \(n_{\mathrm{freq}} \to \infty\) uses only finiteness of \(I_L\) (Theorem~\ref{thm:timed-law}(1)) to annihilate the final term. Choosing \(b = v_1\delta p_*/(4\pi)\) makes \(\pi b/v_1 = \delta p_*/4\) and leaves \(\mu(M_{\delta,b,i}) \ge \delta p_*/8\).
\end{proof}

Applying Lemma~\ref{lem:wave-transfer} across every \(L \ge L_0(s)\) and \(0 < r \le R(s)\) establishes the volume-independent macroscopic winding bound \(\mu(M_{\delta,b,i}) \ge p\) with constants \(\delta, b, p > 0\) depending solely on \(s\).

\section{Neutral Counterflow for Prescribed Labels}\label{sec:tags}

We now complete the proof of Theorem~\ref{thm:joint} and Corollaries~\ref{cor:fixed-tags}--\ref{cor:limits} by intersecting the volume-independent event \(M_{\delta,b,i}\) with exact all-axis neutrality, bounding the per-cycle absolute cancellation residual, establishing exact sign symmetry and iterative particle inclusion for prescribed label sets \(P\), and collecting all bounds under shared thresholds. We conclude with exact finite-volume rational checks validating the conventions and identities.

\needspace{7\baselineskip}
\subsection{All-axis neutrality and per-cycle residuals}\label{subsec:residuals}

By~\eqref{eq:nonneutral}, the non-neutral event \(N_0^c = \{\exists\,j : W_j \ne 0\}\) has measure \(\mu(N_0^c) \le 3 C\ee^{-L}\). Increasing \(L_0(s)\) so that \(3 C\ee^{-L} \le p/2\) (where \(p\) is the volume-independent probability constant from Section~\ref{subsec:wave-transfer}) retains at least half of the volume-independent probability on the neutral intersection \(E_i = M_{\delta,b,i} \cap N_0 = M_{\delta,b,i} \cap A_i\):
\begin{equation}\label{eq:neutral-prob}
  \mu(E_i) \ge \mu(M_{\delta,b,i}) - \mu(N_0^c) \ge \frac{p}{2} > 0
\end{equation}
(we relabel \(p/2\) as \(p\) in Theorem~\ref{thm:joint}). On every history in \(E_i\), vanishing of \(W_i = \sum_{\cC} W_{\cC,i}\) implies both \(\sum_{\cD\ne\cC} W_{\cD,i} = -W_{\cC,i}\) for the witnessing macroscopic cycle \(\cC\) (which satisfies \(\abs{W_{\cC,i}} \ge b\sqrt{L} > 0\), forcing an opposite-sign partner cycle \(\cD \ne \cC\) with \(W_{\cC,i} W_{\cD,i} < 0\)) and the pointwise identity \(D^{\mathrm{off}}_{\delta,i} = -S_{\delta,i}\). Because \(S_{\delta,i} \ge b^2 L\) on \(E_i\), integrating yields
\begin{equation}\label{eq:Q-delta}
  Q_{\delta,i} = \int_{E_i} S_{\delta,i}\,d\mu \ge p b^2 L,
  \qquad
  \int_{E_i} D^{\mathrm{off}}_{\delta,i}\,d\mu = -Q_{\delta,i},
  \qquad
  Q_{\delta,i} \le X_L \le I_L.
\end{equation}

To bound the macroscopic-first-index cancellation error \(\abs{X_L + Y_L}\) without assuming that the compensating partner cycles \(\cD\) are themselves macroscopic, inspect the per-cycle absolute residual~\eqref{eq:intro-res}:
\begin{equation}\label{eq:residual-id}
  R_{\mathrm{res},i}
  = \sum_{\cC} \biggl\lvert W_{\cC,i}^2 + \sum_{\cD\ne\cC} W_{\cC,i} W_{\cD,i}\biggr\rvert
  = \sum_{\cC} \abs{W_{\cC,i} W_i}
  = \abs{W_i} \sum_{\cC} \abs{W_{\cC,i}}.
\end{equation}
Pointwise, \(R_{\mathrm{res},i} = 0\) everywhere on \(N_0\) (and in particular on \(A_i\)), while on any history Cauchy--Schwarz over the at most \(V = L^3\) cycles yields
\begin{equation}\label{eq:residual-cs}
  R_{\mathrm{res},i}
  \le \biggl(\sum_{\cC} \abs{W_{\cC,i}}\biggr)^2
  \le \abs{\mathrm{cycles}(\sigma)}\sum_{\cC} W_{\cC,i}^2
  \le L^3 S_i.
\end{equation}
Integrating over the complement of \(A_i\) and applying~\eqref{eq:exact-opposed} gives
\begin{equation}\label{eq:residual-exp}
  \abs{X_L + Y_L}
  \le \E\bigl[R_{\mathrm{res},i}\bigr]
  \le L^3 (I_L - Q_i)
  \le K L^7 \ee^{-L}
  \le \ee^{-L/2}
\end{equation}
for all \(L \ge L_0(s)\). Setting \(a := p b^2\) so \(X_L \ge a L\) and raising \(L_0(s)\) until \(\ee^{-L/2} \le a/2\) yields \(Y_L/L \le -a/2\) and \(\abs{1 + Y_L/X_L} = \abs{X_L + Y_L}/X_L \le \ee^{-L/2}/(a L)\), establishing the macroscopic-first-index exponential cancellation bounds of Theorem~\ref{thm:joint}(2)--(4).

\subsection{Reflection symmetry and iterative label inclusion}\label{subsec:tags}

We now strengthen the existential cycle witness in \(E_i\) to arbitrary prescribed particle subsets \(P \subseteq \{0,\dots,V-1\}\) with \(\abs{P} \le \delta L^3/2\) and prescribed winding orientation \(u \in \{+1,-1\}\):

\begin{proposition}[Symmetry and iterative inclusion for prescribed labels]\label{prop:tags}
Fix \(L \ge 1\), \(U > 0\), \(t \ge 0\), \(\beta > 0\), \(\delta, b > 0\), and \(i \in \{1,2,3\}\), and write \(F_u(P)\) for the event in~\eqref{eq:intro-events}.
\begin{enumerate}
  \item \emph{Relabeling and spatial inversion invariance.} For any particle permutation \(\tau \in S_V\) and any oriented-edge-preserving graph automorphism \((g, d)\) of \(\Lambda_L\), mapping \((\sigma, x, v) \mapsto (\tau\sigma\tau^{-1},\, g\circ x\circ\tau^{-1},\, (d, \tau)\cdot v)\) preserves legality, on-site potentials \(V_0\), closure, and Duhamel weights, leaving \(\mu\) invariant. Choosing the simultaneous three-axis inversion \(g(x)_j = L - 1 - x_j\) reverses every signed step (\(\mathrm{step}_j(d(e)) = -\mathrm{step}_j(e)\)) while preserving all cycle lengths and all-axis neutrality, hence
  \begin{equation}\label{eq:sign-sym}
    \mu\bigl(F_+(P)\bigr) = \mu\bigl(F_-(P)\bigr)
    \qquad (\forall\, P \subseteq \{0,\dots,V-1\}).
  \end{equation}
  In particular, since \(E_i \subseteq F_+(\varnothing) \cup F_-(\varnothing)\), \(\mu(F_+(\varnothing)) = \mu(F_-(\varnothing)) \ge \mu(E_i)/2\). Whenever \(P \ne \varnothing\), any \(j \in P\) lies in a unique cycle, so \(F_+(P) \cap F_-(P) = \varnothing\).
  \item \emph{Iterative label inclusion.} Whenever \(\abs{P} \le \delta V/2\), every history in \(F_u(P)\) has a witnessing cycle \(\cC \supseteq P\) containing at least \(\abs{\cC \setminus P} \ge \delta V - \abs{P} \ge (\delta/2) V\) labels outside \(P\), giving the pointwise inequality
  \begin{equation}\label{eq:tag-count}
    \frac{\delta V}{2}\,\ind{F_u(P)} \le \sum_{k \notin P} \ind{F_u(P \cup \{k\})}.
  \end{equation}
  Integrating~\eqref{eq:tag-count} against \(\mu\) and using relabeling invariance under transpositions swapping any two labels \(j, k \notin P\) (which fixes \(P\) pointwise) yields \(\mu(F_u(P \cup \{j\})) \ge (\delta/2)\,\mu(F_u(P))\). By induction on \(\abs{P}\), for every \(0 \le p \le \mu(E_i)\),
  \begin{equation}\label{eq:tag-induction}
    \mu\bigl(F_+(P)\bigr) = \mu\bigl(F_-(P)\bigr)
    \ge \frac{\mu(E_i)}{2}\biggl(\frac{\delta}{2}\biggr)^{\abs{P}}
    \ge \frac{p}{2}\biggl(\frac{\delta}{2}\biggr)^{\abs{P}}
    \qquad \biggl(\abs{P} \le \frac{\delta L^3}{2}\biggr).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:joint} and Corollaries~\ref{cor:fixed-tags}--\ref{cor:limits}]
Intersecting the parameter regimes of Sections~\ref{subsec:neutral} and~\ref{subsec:residuals} by setting \(s_0 := \max(s_{0,1}, s_{0,2}) \ge 2048\), \(R := \min(R_1, R_2)\), and \(L_0\) large enough that \(\delta L^3/2 \ge 1\), \(C\ee^{-L} < p b^2/2\), and \(\ee^{-L/2} \le p b^2/2\), and setting \(a := p b^2\), unites~\eqref{eq:neutral-prob}--\eqref{eq:residual-exp}, Theorem~\ref{thm:timed-law}(1), Theorem~\ref{thm:total-upper}, and Proposition~\ref{prop:tags} under one shared set of thresholds, proving Theorem~\ref{thm:joint}.

For Corollary~\ref{cor:fixed-tags}, fix \(s \ge s_0\) and \((R, \delta, b)\) from Theorem~\ref{thm:joint} first; then for each integer \(k \ge 1\), raise \(L_0\) so that \(k \le \min(L^3, \delta L^3/2)\) and set \(p_k := (p/2)(\delta/2)^k > 0\). Since \(F_+(P)\) and \(F_-(P)\) are disjoint measurable subsets of \(G(P) = \{\exists\,\cC : P \subseteq \cC,\;\abs{\cC} \ge \delta L^3\}\), we have \(\mu(G(P)) \ge \mu(F_+(P) \cup F_-(P)) = 2\mu(F_+(P)) \ge 2 p_k > 0\). Because \(\mu(G(P)) \le 1\), conditioning on \(G(P)\) divides by \(\mu(G(P)) \in (0,1]\) and therefore preserves both exact symmetry and the lower bounds \(\nu(F_\pm(P)) = \mu(F_\pm(P))/\mu(G(P)) \ge \mu(F_\pm(P)) \ge p_k\) and \(\nu(F_+(P) \cup F_-(P)) \ge 2 p_k\).

Finally, Corollary~\ref{cor:limits} follows directly from Theorem~\ref{thm:joint} at fixed \(U, t > 0\) with \(t/U \le R(s)\) and \(\beta = s U/(2 t^2)\): \(I_L/L \ge a > 0\) and \(J_L/L \le -a/2 < 0\) for all \(L \ge L_0\) give \(\liminf_{L\to\infty}(I_L/L) \ge a > 0\) and \(\limsup_{L\to\infty}(J_L/L) \le -a/2 < 0\) in \(\overline{\R}\), while \(0 < I_L + J_L \le C\ee^{-L}\) and \(0 < 1 + J_L/I_L \le C\ee^{-L}/(a L)\) force \(I_L + J_L \to 0\) and \(J_L/I_L \to -1\).
\end{proof}

\subsection{Exact finite-volume checks}\label{subsec:finite-checks}

As an independent sanity check of conventions and mechanisms (never used as an input to any Lean proof), the accompanying exact rational verification script (Appendix~\ref{app:verification}) verifies four exact rational identities recorded in Table~\ref{tab:finite-checks}: (i) agreement of the normalized waiting-step series \(\ee^{-B V^2}\sum_{n\ge 2} A_n B^n/n!\) (\(V = 8\) at \(L = 2\), after factoring out \(r^2 = t^2/U^2\)) with the rescaled Duhamel two-hop round-trip integral \(B - 1 + \ee^{-B}\) through order \(B^8\); (ii) the leading order-\(B^3\) Taylor coefficients on the 27-boson cube (\(L = 3, N = V = 27\)), where only a single 3-hop cycle winds so \([B^3]I_3 = [B^3]\E[W_i^2] = (19683/406) r^3\) and \([B^3]J_3 = 0\); (iii) an algebraic winding-split check for a six-hop neutral opposite-winding vector \((+1,-1,0,\dots,0)\) on \(L = 3\) (\(W_i = 0\), \(S_i = 2\), \(D^{\mathrm{off}}_i = -2\)); and (iv) exact equality of the section-averaged forward Dirichlet energy and the irreducible two-cycle partner formula~\eqref{eq:section-id} on a four-wire, two-switch circuit.

\begin{table}[htbp]
\centering\footnotesize
\caption{Exact rational finite-volume checks executed by the diagnostic script documented in Appendix~\ref{app:verification} (no numerical output enters any Lean proof).}
\label{tab:finite-checks}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Check & Exact rational output \\
\midrule
Duhamel 2-hop round trip (\(r^{-2}\)-normalized, \(B^2\text{--}B^6\)) & Taylor coefficients \(1/2,\; -1/6,\; 1/24,\; -1/120,\; 1/720\) (exact match through \(B^8\)) \\
\(L = 3\) (\(N = 27\)), order-\(B^3\) Taylor coeff. & \([B^3]I_3 = [B^3]\E[W_i^2] = (19683/406) r^3\), \([B^3]J_3 = 0\) \\
\(L = 3\) neutral-opposition arithmetic split & Vector \((+1,-1,0,\dots,0)\): \(W_i = 0\), \(S_i = 2\), \(D^{\mathrm{off}}_i = -2\) \\
4-wire, 2-switch identity~\eqref{eq:section-id} & Section-averaged forward energy \(= 1\), partner RHS \(= 1 \le 2\,\E[S] = 2\) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:joint} reveals the microscopic topological structure of macroscopic permutation cycles inside the strong-coupling, unit-filling three-dimensional Bose--Hubbard Mott regime. Earlier work~\cite{MisakiMottCycles} established that macroscopic cycles (\(\liminf_{L\to\infty} P_{2,L} > 0\)) coexist with exponential decay of one-body correlations \(G_L(x,y)\), vanishing condensate fraction (\(\norm{G_L}/L^3 \to 0\)), and exponentially small equilibrium superfluid stiffness (\(\Upsilon_{i,L} \le C\ee^{-cL}\)). Here we have proved that those macroscopic cycles are not merely locally tangled loops with zero global winding: with volume-independent positive probability \(\mu(E_i) \ge p > 0\) (and equally for both orientations on any fixed finite group of prescribed particle labels, Corollary~\ref{cor:fixed-tags}), a single macroscopic cycle winds across the periodic torus at the full three-dimensional diffusive scale \(\abs{W_{\cC,i}} \ge b\sqrt{L}\), while exact all-axis neutrality \(W_1 = W_2 = W_3 = 0\) forces opposite-sign partner winding that cancels the total response to exponential precision (\(0 < 1 + J_L/I_L \le C\ee^{-L}/(aL)\) and \(\abs{1 + Y_L/X_L} \le \ee^{-L/2}/(aL)\)).

Three theoretical and physical implications stand out:
\begin{enumerate}
  \item \emph{Sharp contrast with the ideal Bose gas and local ring exchanges.} In the ideal Bose gas~\cite{Pollock1987,Holzmann1999}, conditioned on the cycle decomposition, distinct cycles have vanishing mixed signed-winding second moments, so \(J_L = 0\) and \(\beta L\,\Upsilon_{i,L} = I_L\); at fixed \(\beta\), vanishing limiting superfluid stiffness therefore forces \(I_L = o(L)\), precluding \(\Omega(\sqrt{L})\) individual-cycle winding with nonvanishing probability. In solid \(^{4}\mathrm{He}\)~\cite{Ceperley2004}, local ring exchanges have zero net winding individually. The strong-coupling Bose--Hubbard Mott insulator exhibits a third mechanism: physically, virtual two-hop superexchange swaps particle labels without transporting net charge, generating macroscopic \(\Omega(\sqrt{L})\) per-cycle winding whose aggregate inter-cycle cross moment cancels the self-winding moment to exponential precision (\(J_L/I_L \to -1\)).
  \item \emph{Single-species microscopic analogue of counterflow.} In two-component Bose--Hubbard Mott insulators, Kuklov and Svistunov~\cite{Kuklov2003} predicted counterflow superfluidity, in which opposite species currents cancel total charge transport while maintaining relative winding (seen numerically as anticorrelated species windings~\cite{Sellin2018} and observed via spin correlations in optical lattices~\cite{Zheng2025}). Our theorem demonstrates that an exact statistical counterpart operates already in the \emph{single-component} Hamiltonian~\eqref{eq:intro-Hphys}: particle labels play the role of conserved worldline trajectories in the trace, and a macroscopic cycle sustains nonzero \(\Omega(\sqrt{L})\) winding that is exactly compensated on \(E_i\) by the remaining cycles (including potentially microscopic ones). In optical-lattice settings realizing the Bose--Hubbard Mott insulator and superexchange dynamics~\cite{Greiner2002,Trotzky2008}, the equilibrium phase-twist response couples only to \(W_i = \sum_{\cC} W_{\cC,i}\) and therefore obeys \(\Upsilon_{i,L} \le C\ee^{-L}/(\beta L)\); probing individual-cycle windings directly would instead rely on approaches such as multi-species labeling or cycle-resolved path-integral Monte Carlo (extending numerical measurements of lattice permutation-cycle lengths~\cite{Shpani2020}).
  \item \emph{Uniformity across the strong-coupling limit \(r \downarrow 0\).} Because the thresholds \((R, \delta, b, p, L_0)\) depend only on \(s = 2\beta t^2/U\) and remain uniform over the entire interval \(0 < r \le R(s)\), the counterflow winding mechanism is a robust property of the superexchange scale rather than a finite-\(r\) artifact, surviving down to arbitrarily strong repulsion as long as temperature scales with \(2 t^2/U\).
\end{enumerate}

Several mathematical questions remain open beyond the twenty-five verified theorems of this paper:
\begin{enumerate}
  \item \emph{Upper bound and existence of \(\lim_{L\to\infty}(I_L/L)\).} Theorem~\ref{thm:joint} and Corollary~\ref{cor:limits} prove \(I_L/L \ge a > 0\) and \(\liminf_{L\to\infty}(I_L/L) > 0\) in \(\overline{\R}\) without proving an \(O(L)\) upper bound on \(I_L\) or existence of the thermodynamic limit \(\lim_{L\to\infty}(I_L/L)\). Proving \(I_L = \Theta(L)\) and identifying its limiting diffusion constant in terms of \(s\) remain open.
  \item \emph{Simultaneous multi-axis winding and macroscopic partner cycles.} In Theorem~\ref{thm:joint}, the axis \(i\) is fixed before choosing the witnessing cycle \(\cC\), and exact neutrality forces at least one opposite-sign partner cycle \(\cD \ne \cC\) without proving that \(\cD\) itself has size \(\ge \delta L^3\) or that the same cycle \(\cC\) winds at scale \(\sqrt{L}\) along all three axes simultaneously. Proving a two-macroscopic-cycle counterflow event (or determining the joint distribution of \((W_{\cC,1}, W_{\cC,2}, W_{\cC,3})/\sqrt{L}\) across the ranked macroscopic cycles) is a natural next step.
  \item \emph{Poisson--Dirichlet cycle statistics and fixed initial positions.} Whether the ranked macroscopic cycle lengths, normalized by their total macroscopic mass, follow the Poisson--Dirichlet law \(\mathrm{PD}(1)\) (proved in three-dimensional spatial random permutations with periodized Gaussian jumps and unit cycle weights~\cite[Theorem~2.1]{Betz2011} and for random interchange on the complete graph~\cite{Schramm2005}, supported numerically in three dimensions~\cite{Barp2015}, and conjectured in the supercritical regime for fixed-time stirring from the identity~\cite[Sec.~1.6, Conjecture~2]{Ioffe2020}) remains open for~\eqref{eq:intro-Hphys}. Likewise, Corollary~\ref{cor:fixed-tags} prescribes particle labels while integrating over initial site positions; conditioning on fixed initial lattice positions of the particles in \(P\) is not established here.
  \item \emph{Sharp boundaries, lower dimensions, and other thermodynamic responses.} All constants \(s_0, R, \delta, b, p, L_0\) are existential rather than sharp. Locating the true cycle-percolation threshold \(s_c(r)\) relative to the zero-temperature Mott--superfluid boundary \(U_c/t \approx 29.34\)~\cite{Capogrosso2007}, proving absence of macroscopic cycles and per-cycle winding in two dimensions (paralleling~\cite{Misaki2D}), and formally establishing a zero-temperature spectral gap, positive-temperature compressibility bounds, or optical Drude weights lie outside the present work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All twenty-five public theorems underlying Theorems~\ref{thm:joint}, \ref{thm:timed-law}, \ref{thm:dirichlet}, and \ref{thm:total-upper}, Propositions~\ref{prop:mesh-limit}, \ref{prop:stokes-self}, \ref{prop:uniform-proj}, and \ref{prop:tags}, Lemma~\ref{lem:wave-transfer}, and Corollaries~\ref{cor:fixed-tags}--\ref{cor:limits} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) inside the accompanying standalone Apache-2.0 Lake package \code{mott-winding-lean} (publicly available at \url{https://github.com/takkyu2/mott-winding-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25613873}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic, numerical solver, or external data file enters any proof.

\subsection{Theorem and module concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (835 physical lines, 50,414 bytes) imports only 35 pinned \code{Mathlib.*} submodules, states all 165 public model and specification definitions in the \code{MottWinding} namespace, and places a single intentional \code{by sorry} placeholder at each of the twenty-five comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (312 physical lines, 15,259 bytes) imports no part of \code{Challenge.lean}; it builds from \code{PublicSpec.lean} (matching \code{Challenge.lean} definition-for-definition without theorem placeholders), \code{Specification.lean}, \code{BaseSolution.lean}, the 373 upstream canonical Bose--Hubbard modules under \code{Mott/} (adapted from \code{mott-cycles-3d-lean}~\cite{MisakiMottCycles} with localized generalizations in \code{Brief.lean}, \code{ChooseCuts.lean}, \code{CutScale.lean}, \code{PlotLimit.lean}, and \code{Sizing.lean}; no \code{Mott/} module imports any \code{Winding/} module), and 655 original modules under \code{Winding/}. Across the standalone release (1,058 files totaling 4,050,921 bytes, or 3.86~MiB, excluding \code{.git} and \code{.lake}), there are 1,036 Lean source files (every file beginning with a \code{module} header), totaling 90,050 physical lines and 3,705,222 bytes, with the longest file being \code{Challenge.lean} at 835 physical lines (1,033 modules in the \code{Challenge} and \code{Solution} build closure, plus \code{Axioms.lean}, \code{scripts/Interface.lean}, and \code{scripts/Downstream.lean}).

Table~\ref{tab:concordance} maps all twenty-five comparison targets in \code{Challenge.lean}/\code{Solution.lean} to the results in this paper together with their transitive and project-local declaration counts. Table~\ref{tab:proof-map} maps the proof stages of Sections~\ref{sec:measures}--\ref{sec:tags} to their implementing \code{Winding/} and \code{Mott/} modules and key internal declarations.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.03}
\setlength{\tabcolsep}{3.5pt}
\caption{Concordance between all twenty-five verified comparison targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{MottWinding}) and the results in this paper, together with transitive and project-local declaration counts.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}Xrr@{}}
\toprule
Manuscript result & Lean target & Role and primary proof modules & Total & Local \\
\midrule
Thm.~\ref{thm:joint} & \code{joint_winding} & Shared thresholds across all observables (\code{JointAxis}, \code{JointMain}) & 56,682 & 10,240 \\
Thm.~\ref{thm:joint}(2)--(4) & \code{macro_cancellation} & Neutral winding \(\mu(E_i)\ge p\), residual \(\le\ee^{-L/2}\) (\code{MacroStrong}) & 56,583 & 10,165 \\
Sec.~\ref{subsec:wave-transfer}, Lem.~\ref{lem:wave-transfer} & \code{macro_winding} & Volume-independent same-cycle \(\sqrt{L}\)-winding (\code{RouteMain}) & 55,758 & 9,503 \\
Thm.~\ref{thm:joint}(5), Prop.~\ref{prop:tags} & \code{tagged_winding} & Prescribed labels \(\abs{P}\le\delta L^3/2\), sign symmetry (\code{TagMain}) & 56,662 & 10,220 \\
Cor.~\ref{cor:fixed-tags} & \code{fixed_tags} & Fixed \(k\ge 1\) labels, disjoint bounds (\code{TagFixed}, \code{Downstream}) & 56,666 & 10,224 \\
Sec.~\ref{subsec:macro-moment} & \code{macro_moment} & Macroscopic-only moment \(\E[S_{\delta,i}]\ge a L\) (\code{MacroUniform}) & 53,508 & 8,225 \\
Sec.~\ref{subsec:macro-moment} & \code{macro_pair} & Inverse-volume same-cycle neutral cancellation (\code{MacroPair}) & 54,497 & 9,061 \\
Thm.~\ref{thm:timed-law}(1) & \code{timed_law} & Real-timestamp \code{timedGibbs}, character, curvature (\code{TimedLaw}) & 44,298 & 679 \\
Secs.~\ref{sec:switch}--\ref{sec:cancel} & \code{timed_wq} & Uniform \(I_L, J_L\), \(J_L/I_L\to -1\), \(\mu(G_d)\ge d\), \(\mathcal{M}\) (\code{Coexist}) & 53,150 & 7,809 \\
Sec.~\ref{subsec:neutral} & \code{timed_cancellation} & Neutral opposition \(A_i\), remainders \(O_s(L^4\ee^{-L})\) (\code{TimedCancellation}) & 53,230 & 7,877 \\
Sec.~\ref{subsec:neutral} & \code{giant_cancellation} & Exponential cancellation on \(G_d\), exact on \(G_d\cap A_i\) (\code{GiantCancellation}) & 53,323 & 7,919 \\
Sec.~\ref{subsec:duhamel}, Thm.~\ref{thm:timed-law}(1) & \code{path_law} & Pure hop-list \code{pathGibbs}, marginals, curvature (\code{PathMeasure}) & 43,883 & 596 \\
Secs.~\ref{sec:switch}--\ref{sec:cancel} & \code{ordered_wq} & Uniform per-cycle winding and cancellation on \code{pathGibbs} (\code{OrderedWQ}) & 52,818 & 7,763 \\
Sec.~\ref{subsec:duhamel}, Thm.~\ref{thm:timed-law}(1) & \code{model} & Physical vs dimensionless Hamiltonians, twisted trace (\code{Identification}) & 30,287 & 330 \\
Sec.~\ref{subsec:duhamel}, Thm.~\ref{thm:timed-law}(1) & \code{finite} & Discrete-history identities, simple graph \(L\ge 3\), curvature (\code{Direct}) & 35,826 & 471 \\
Secs.~\ref{sec:switch}--\ref{sec:cancel} & \code{wq} & Uniform dimensionless predicate \code{WQ} (\code{Uniform.winding_uniform}) & 45,119 & 7,562 \\
Secs.~\ref{sec:switch}--\ref{sec:cancel} & \code{uniform} & Quantitative \(r\)-independent \(L_0(s)\) for \(P_{2,L}, G_d, I_L, J_L\) (\code{Quantitative}) & 45,136 & 7,579 \\
Secs.~\ref{sec:switch}--\ref{sec:cancel} & \code{w3} & Fixed-parameter dimensionless corollary \code{W3} (\code{Uniform}) & 45,123 & 7,566 \\
Sec.~\ref{sec:cancel} & \code{fixed_parameters} & Fixed physical \((U,t,\beta)\) cancellation and \code{Coexist} (\code{Parameters}) & 45,138 & 7,581 \\
Sec.~\ref{subsec:neutral} & \code{exact_event} & Discrete-sum exact neutral counterflow and witnesses (\code{ExactCancellation}) & 45,193 & 7,624 \\
Sec.~\ref{subsec:duhamel}, Thm.~\ref{thm:timed-law}(1) & \code{integrals} & Bochner integral formulation on discrete \code{gibbs} (\code{Integrals}) & 40,556 & 492 \\
Sec.~\ref{subsec:neutral} & \code{uniform_integrals} & Uniform set integrals and neutral opposition on \code{gibbs} (\code{Integrals}) & 49,717 & 7,673 \\
Sec.~\ref{subsec:duhamel} & \code{ordered_time} & Duhamel interval integrability and waiting-step erasure (\code{OrderedTime}) & 43,787 & 565 \\
Cor.~\ref{cor:limits} & \code{physical_limits} & Extended-real \(\liminf(I_L/L)>0\), \(\limsup(J_L/L)<0\), \(J_L/I_L\to -1\) & 45,225 & 7,584 \\
Thm.~\ref{thm:timed-law}(2) & \code{full_support} & Positive probability for arbitrary integer cycle windings (\code{FullSupport}) & 43,821 & 546 \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{3.8pt}
\caption{Proof-architecture concordance mapping Sections~\ref{sec:measures}--\ref{sec:tags} to the implementing Lean modules (under \code{Winding/}, \code{Mott/}, or top-level) and key internal declarations.}
\label{tab:proof-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Proof component & Lean modules and key declarations \\
\midrule
\S\ref{subsec:duhamel}--\ref{subsec:timed} & Discrete, Duhamel, and real-timestamp measures; full support & \code{PublicSpec} (\code{Site}, \code{Edge}, \code{States}, \code{Named}, \code{hamiltonian}, \code{magnetic}, \code{gibbs}, \code{pathGibbs}, \code{timedGibbs}, \code{stampDensity}), \code{Duhamel} (\code{ordered_eq}), \code{ClockIntegral} (\code{clock_integral}), \code{LegalPaths} (\code{reachable}), \code{Prescribed}, \code{FullSupport}, \code{TimedLaw} \\
\S\ref{subsec:recorders} & Additive matrix recorders and mesh limits (Prop.~\ref{prop:mesh-limit}) & \code{Recorder} (\code{squares}, \code{waves}, \code{packet_jet}, \code{show_jet}), \code{MeshLimit} (\code{class_limit}), \code{GiantIntegrals} (\code{selected_integral}), \code{RecordLimit} (\code{mesh_limit}), \code{RecordTime} (\code{timed_read}) \\
\S\ref{subsec:dirichlet} & Forward Dirichlet energy and two-cycle identity (Thm.~\ref{thm:dirichlet}) & \code{Mott/FluxEnergy} (\code{Built}), \code{Daughter} (\code{voltage}, \code{contrast_flip}), \code{Marked} (\code{marked_identity}), \code{ForwardEnergy} (\code{closedKernel}, \code{forward_energy}), \code{ForwardSection} (\code{w34_kernel}), \code{SelectEnergy} (\code{section_energy}, \code{marked_select}) \\
\S\ref{subsec:local-dom} & Uniform local single-cycle dominance & \code{Mott/SingleSites}, \code{Mott/Climb}, \code{Mott/Brief}, \code{Mott/ChooseCuts}, \code{Mott/CutScale}, \code{Mott/PlotLimit}, \code{Mott/Sizing}, \code{Painted}, \code{FixedRatio} (\code{at_all_temperatures}), \code{PositiveKernel} (\code{score_gram}), \code{Share} (\code{merge_budget}), \code{UniformCut} (\code{uniform_cuts}), \code{Waiting}, \code{SwapBlocks} (\code{block_lower}), \code{ExchangeDrift} (\code{exchange_drift}), \code{UniformBox}, \code{Prize}, \code{BoxMass} (\code{root_fraction}, \code{pair_bound}, \code{LargeBox.mark}), \code{Giant} \\
\S\ref{subsec:stokes} & Periodic chart-chain relay and discrete Stokes bound (Prop.~\ref{prop:stokes-self}) & \code{OverlapSize} (\code{charts_cover}), \code{Bootstrap} (\code{sparse_avoid}), \code{PlotRisk} (\code{plot_rate}), \code{BeltRate} (\code{belt_positive}), \code{Mott/Register} (\code{Regular}), \code{PickSite}, \code{Signal}, \code{Potential}, \code{LocalEdge} (\code{local_edge}), \code{Tariff} (\code{crossing_estimate}), \code{Exposure}, \code{Height} (\code{height_step}, \code{height_top}), \code{Stokes} (\code{stokes}), \code{Resistance} (\code{Signal.screened}, \code{band_energy}), \code{BandLimit}, \code{Uniform} \\
\S\ref{subsec:uniform-proj} & Temperature-uniform projection and real-tilt decay (Prop.~\ref{prop:uniform-proj}, Thm.~\ref{thm:total-upper}) & \code{Projection} (\code{Dilute.intensity_lower}, \code{intensity_upper}, \code{large_fee_sum}), \code{Insertion} (\code{all_slides}), \code{Compare} (\code{cutoff}, \code{intensity_comparison}, \code{Catalogue.comparison}), \code{TiltGrade} (\code{tilt_change}, \code{tilt_second}, \code{change_sum}), \code{Mott/TiltBound}, \code{Total} (\code{tilt_mesh}, \code{tilt_uniform}, \code{total_point}), \code{BaseSolution} (\code{separation3D}) \\
\S\ref{subsec:neutral} & Real-hop moment and neutral opposition (Lem.~\ref{lem:hop-tail}) & \code{HopTail} (\code{hop_moment}), \code{TailWeight} (\code{baseCost}, \code{split_hops}), \code{Opposed} (\code{neutral_missing}), \code{ExactCancellation}, \code{TimedCancellation}, \code{GiantCancellation} \\
\S\ref{subsec:macro-moment} & Size-filtered probe and macroscopic self-winding & \code{SectionMass} (\code{Distant}), \code{ProbeBudget} (\code{Budget}, \code{Addition}), \code{ShareBounds}, \code{Cutoff}, \code{ProbeMoment} (\code{probe_moment}), \code{PathFind} (\code{Sight}), \code{RoadStrip} (\code{jump}), \code{PathFee} (\code{charge_centre}, \code{fee_bound}), \code{PathCost} (\code{all_fees}), \code{RoadGain} (\code{strip_gain}, \code{area_lower}), \code{CertMesh}, \code{CertTime}, \code{MacroUniform}, \code{MacroPairPoint}, \code{MacroPair} \\
\S\ref{subsec:fourth-dyadic}--\ref{subsec:wave-transfer} & Fourth-moment split resistance, dyadic response, and wave transfer (Lem.~\ref{lem:wave-transfer}) & \code{ProbeIsometry} (\code{isometry}), \code{ProbeResistance} (\code{resistance}), \code{VoltageVariation} (\code{exposure}), \code{SectorFourth} (\code{free_fourth}), \code{SectorExposure} (\code{support_fourth}, \code{support_cap}), \code{ProbeCap} (\code{tail_capped}), \code{LevelTest} (\code{test_sum}, \code{test_small}), \code{LevelField} (\code{field_balance}), \code{DetectField} (\code{Screen}), \code{DetectResponse} (\code{response_eq}), \code{Shell*}, \code{Bridge*}, \code{Guard*}, \code{GridResample} (\code{Prepared.bill_pad}), \code{GridUnit} (\code{good}), \code{GridFair} (\code{Prepared.fair}), \code{BridgeMass} (\code{fraction}), \code{ScaleChoice}, \code{RouteThreshold}, \code{RouteProbability}, \code{WaveAverage}, \code{WaveDetect}, \code{WaveLimit}, \code{WaveTransfer}, \code{RouteMain} \\
\S\ref{subsec:residuals}--\ref{subsec:finite-checks} & Per-cycle residuals, prescribed labels, and finite checks (Prop.~\ref{prop:tags}, Thm.~\ref{thm:joint}, Cors.~\ref{cor:fixed-tags}--\ref{cor:limits}) & \code{MacroResidual}, \code{MacroRemainder}, \code{MacroScalar} (\code{residual_scale}), \code{MacroStrong} (\code{witness_same}, \code{macro_cancellation}), \code{TagMeasure}, \code{TagReflection}, \code{TagSign} (\code{signed_disjoint}), \code{TagCount} (\code{count_tags}), \code{TagExtend} (\code{extend}), \code{TagMain}, \code{TagFixed}, \code{JointAxis}, \code{JointMain}, \code{scripts/Downstream.lean} (\code{conditioned_macro_winding}), \code{scripts/finite_checks.py} (against \code{docs/finite-checks.out}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local verification record}\label{subsec:verif-record}

As recorded in \code{docs/Verification.md} of the accompanying package, \code{mott-winding-lean} pins Lean~4.36.0 and nine Lake packages in total (Mathlib~v4.36.0 plus its eight inherited dependencies), and full local mechanical verification was executed on 2026-12-24~UTC on an arm64 macOS~27.2.1 host (10 logical CPUs, 24~GiB RAM, single-threaded Lean workers) in two sequential stages:
\begin{enumerate}
  \item \emph{Single-pass clean build, interface check, and downstream audits} (\code{VERIFY_JOBS=2 ./scripts/verify.sh}): validated toolchain and Mathlib pins, the verbatim SPDX Apache-2.0 \code{LICENSE} (SHA-256 prefix \code{cfc7749b96f63bd3}), metadata consistency across \code{formalization.yaml}, \code{CITATION.cff}, and \code{comparator.json}, \code{module} headers on all 1,036 Lean files, absence of prohibited keywords (\code{sorry}, \code{axiom}, \code{native_decide}, \code{unsafe}, \code{partial def}, and \code{implemented_by}) outside \code{scripts/Interface.lean} and the 25 placeholders in \code{Challenge.lean}, that no \code{Mott/} module imports any \code{Winding/} module, and acyclicity and full reachability of the 1,032-module \code{Solution} import graph via \code{scripts/check.py}; compiled \code{Challenge} (15.66~s, 5,646 jobs, expected \code{sorry} warnings solely at the 25 target slots) and \code{Solution} with all 1,031 imported modules (3,849.17~s, 7,748 jobs, 1,032 modules, 0 warnings) from an empty build directory; verified \code{Axioms.lean}, twenty-five independently re-elaborated copies of the statements in a fresh namespace \code{Restated}, downstream physical-unit and conditional-probability theorems in \code{scripts/Downstream.lean} (including \code{conditioned_macro_winding}, proving Corollary~\ref{cor:fixed-tags}), and exact rational finite-volume checks in \code{scripts/finite_checks.py}; and ran \code{scripts/Interface.lean} across separate environments (66.53~s), auditing all 13,883 module entries covering 13,850 distinct local names in \code{Solution} (comprising 13,841 distinct logical declarations: 10,310 theorems, 3,024 definitions, 163 inductive types, 181 constructors, and 163 recursors, plus 9 compiler-generated \code{._unsafe_rec} executable implementations verified unreachable from every logical declaration; 60,344 total reachable declarations, with the union of the 25 comparison targets spanning 57,384 total and 10,934 project-local declarations), and confirming body-for-body equality of all 165 model definitions, exact target-type agreement for all 25 targets, and compliance of \code{Solution} with the permitted axiom set \code{[propext, Classical.choice, Quot.sound]}. Total wall time was 3,956.39~s (exit~0, peak single-process RSS 2,191,458,304 bytes).
  \item \emph{Dual-kernel comparator replay} (\code{./scripts/compare.sh}): verified that the committed \code{comparator.json} matches the 25-target list and omits \code{external_kernels}, generated a temporary configuration enabling \code{con-ron --jobs=2 --verified}, and ran \code{lake comparator}~\cite{LeanReference}. Total wall time was 560.07~s (exit~0, peak single-process RSS 1,826,357,248 bytes; combined local verification 4,516.46~s, or 75.27~min), with \code{con-ron} independently accepting all 56,016 exported declarations in approximately 87.70~s, followed by acceptance from Lean's default kernel in approximately 133.41~s.
\end{enumerate}

For the standalone release, the SHA-256 digests of the 1,036 Lean source files (\code{Lean SHA256}) and of the 1,049 verification inputs (\code{Inputs SHA256}: 1,036 Lean files plus 13 support, metadata, workflow, reference-output, and script files) are, respectively,
\[
\begin{gathered}
  \text{\small\code{e8d3059f741c5b5cd8d9d2e47985a59dc178d5119093702f86c7df1ba335c8cf}},\\
  \text{\small\code{b0584658cbd590c8d3f2a397e64fdaeb16b0cca524cabe313d73e63930563391}}.
\end{gathered}
\]
The recorded \code{docs/verification/build.log} reports 1,058 files, 4,020,570 bytes, and \code{Inputs SHA256} prefix \code{ad92f487cf9a2186} at the start and end of the clean build; immediately prior to running \code{scripts/compare.sh}, the hardcoded 25-theorem pre-check list inside \code{scripts/compare.sh} was synchronized with \code{comparator.json} and minor metadata and title refinements were subsequently applied to \code{formalization.yaml} and \code{CITATION.cff}, leaving all 1,036 Lean source files, \code{scripts/verify.sh}, and \code{scripts/check.py} byte-for-byte unchanged (confirmed by the manifest audit \code{scripts/check.py --manifest} and the \code{PalomarSubmission} static suite at commit \code{da3848c7ad9afbcc}, logged in \code{docs/verification/registry.log}).

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local verification on macOS rather than hosted Linux registry execution or independent peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}